\documentclass[11pt,a4paper]{article}
\usepackage[hmargin=26.5mm,top=24mm,bottom=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,mathtools,amssymb,amsthm,booktabs,enumitem,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!43!black,citecolor=teal!58!black,
            urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Deterministic Smith and Hermite Forms via Schur Complements},
  pdfauthor={Yang Zhou and Mingsheng Wang},
  pdfsubject={Bit complexity of exact linear algebra over the integers},
  pdfkeywords={Smith normal form, Hermite normal form, derandomization, integer matrices}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathsf T}
\newcommand{\I}{\mathbf I}
\newcommand{\soft}{\widetilde O}
\newcommand{\imf}{\mathcal I}
\newcommand{\row}{\mathcal L}
\newcommand{\rel}{\mathcal R}
\newcommand{\norm}[1]{\lVert#1\rVert_2}
\newcommand{\mx}[1]{\lVert#1\rVert_{\max}}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\bit}{bit}
\DeclareMathOperator{\htm}{ht}
\DeclareMathOperator{\cmod}{cmod}
\DeclareMathOperator{\rmod}{rmod}
\setlist[enumerate]{leftmargin=*,itemsep=3pt,topsep=4pt}
\allowdisplaybreaks[1]
\title{Deterministic Smith and Hermite Forms\\[2pt]via Schur Complements}
\author{Yang Zhou\qquad Mingsheng Wang\\[3pt]
  \small Institute of Information Engineering, Chinese Academy of Sciences, Beijing, China}
\date{27 December 2026}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
    {\LARGE\bfseries\@title\par}%
    \ifx\@author\@empty\else
      \vspace{1em}{\large\begin{tabular}[t]{c}\@author\end{tabular}\par}%
    \fi
    \ifx\@date\@empty\else\vspace{.6em}{\@date\par}\fi
  \end{center}}
\makeatother

\begin{document}
\maketitle
\begin{abstract}
We compute the Smith normal form of an integer matrix with at most
$n$ rows and columns and $H$-bit entries deterministically in
$\widetilde{O}(n^{\omega+o(1)}H)$ bit operations, where $\omega$ is the
matrix multiplication exponent. For nonsingular inputs we also
compute cyclic generators of the image of the inverse modulo integers.
The key step compresses a Schur complement. We select a pivot of
order $n-\ell$ with a bound on its inverse, where
$\ell=\Theta(n/\log(2n))$. Scaling clears the small Smith denominators.
The remaining fractions require only $O(\ell)$ auxiliary coordinates,
giving a smaller integer system from which we recover the generators.
The same bound covers rank, column rank profile, determinant and
solving over $\mathbb{Q}$ or $\mathbb{Z}$ with one right-hand side. In the rational
case we minimize the common denominator.
We obtain the row Hermite normal form explicitly for full column rank
and in factored form for arbitrary rank.
\end{abstract}

\section{Introduction}\label{sec:intro}

For a nonsingular integer matrix $\mathbf A$ of order $n$, the finite
group $\mathbf A^{-1}\Z^n/\Z^n$ connects two canonical forms.
Its cyclic orders are the Smith entries. The integer rows whose
pairings with the group vanish modulo one form the row lattice of
$\mathbf A$, whose canonical basis is the Hermite form. To recover
this lattice one needs to know how the group sits in $(\Q/\Z)^n$.
Cyclic generators retain that information.

Labahn and Storjohann \cite[Section~11]{LS} asked whether both forms
can be computed deterministically at the bit cost of matrix
multiplication, up to subpolynomial factors. Their Hermite algorithm
calls a randomized procedure for Smith generators on the input and
again at each level of a recursion. We answer their question by giving
a deterministic construction of the generators. For rectangular
matrices we also give a deterministic method to find independent rows
and columns.

\subsection{Results}\label{sec:results}
We count worst-case bit operations. The dimensions of the integer
input $\mathbf A$ are at most $n$ and its entries have magnitude below
$2^H$, with $H\ge1$. All logarithms are binary and $\soft$ suppresses
powers of $\log(2nH)$. Write $\omega$ for the matrix multiplication
exponent. Multiplying two order-$m$ matrices of $u$-bit integers costs
$\soft(m^{\omega+o(1)}u)$ bit operations. We prove bounds with
exponent $\omega+o(1)$ by establishing them for $\omega+\varepsilon$
for every fixed $\varepsilon>0$.

For nonsingular $\mathbf A$ of order $n$, its Smith normal form (SNF)
is the positive diagonal $\mathbf S=\diag(s_1,\ldots,s_n)$ obtained by
unimodular row and column operations, with $s_i\mid s_{i+1}$. A
\emph{reduced right Smith massager} is a matrix
$\mathbf F=[\,\mathbf f_1\ \cdots\ \mathbf f_n\,]\in\Z^{n\times n}$
with $0\le F_{ji}<s_i$ such that the classes
$\mathbf f_i/s_i$ have orders $s_i$ and generate
$\mathbf A^{-1}\Z^n/\Z^n$ as a direct sum. Section~\ref{sec:images}
gives the equivalence with the congruence definition of
Birmpilis, Labahn and Storjohann \cite[Definition~1]{BLS23}.

\begin{theorem}[Smith generators]\label{thm:main}
For nonsingular $\mathbf A\in\Z^{n\times n}$, one can compute
$\mathbf S$ and a reduced right Smith massager $\mathbf F$
deterministically in $\soft(n^{\omega+o(1)}H)$ bit operations.
One may replace $H$ by the average column bit length or by the
average row bit length.
\end{theorem}

The bit length of a column or row is the maximum bit length of its
entries, counting zero as one bit. This refinement matters even on
inputs with uniformly short entries. A single $s_i$ may have
$\Theta(nH)$ bits, but Hadamard's bound gives
$\sum_i\log s_i=\log|\det\mathbf A|\le n(H+\tfrac12\log n)$.
The entire reduced massager therefore occupies
$O(n^2(H+\log(2n)))$ bits. This bound is crucial when a recursive
input is formed from Smith data. The output does not include the two
unimodular multipliers of a Smith decomposition.

For a matrix of rank $r$ we list its $r$ positive Smith entries followed
by zeros up to the smaller dimension. We use row Hermite normal form
(HNF), with increasing pivot positions, positive pivots, entries above
a pivot reduced to least nonnegative residues, and zero rows last.
The Hermite basis $\mathbf H$ consists of its nonzero rows. The
\emph{column rank profile} $\mathcal P$ lists, in input order, the
columns that increase the rank of the preceding prefix.

\begin{theorem}[Matrices of arbitrary rank]\label{thm:apps}
For any integer input $\mathbf A$ as above, the following tasks admit
deterministic algorithms using $\soft(n^{\omega+o(1)}H)$ bit operations.
\begin{enumerate}
\item Compute the rank $r$, an odd prime preserving the rank, a
nonsingular minor of order $r$, the column rank profile $\mathcal P$,
and the SNF. For a square input, compute the signed determinant.
\item Compute the HNF explicitly for full column rank. In general
return indices $\mathcal J$ of $r$ independent rows and the Hermite
basis $\mathbf H_{\mathcal P}$ of the profile columns. Writing
$\mathbf A_{\mathcal J}$ for the selected rows and
$\mathbf W_{\mathcal P}=\mathbf A_{\mathcal J,\mathcal P}$, the output
represents the full Hermite basis by
\begin{equation}\label{eq:compact}
   \mathbf H=\mathbf H_{\mathcal P}\mathbf W_{\mathcal P}^{-1}\mathbf A_{\mathcal J}.
\end{equation}
Any specified column can be expanded within the same bit bound.
\item Given an integer right-hand side of height at most $H$, decide
solvability and return a solution if one exists, over either $\Q$ or $\Z$.
Over $\Q$ one can minimize the common denominator of the solution.
\end{enumerate}
\end{theorem}

The output distinction in part~2 is necessary for subcubic exponents.
Even for square inputs, the nonpivot columns of an explicit HNF can
require $\Omega(n^3H)$ bits in the usual entrywise encoding
(Section~\ref{sec:outputs}).

\paragraph{A concrete exponent.}
Pass \cite[Theorem~1.1 and Section~4.3]{Pass} proves $\omega\le9/4$
using $O(u+\log(2m))$-bit intermediate integers for each fixed exponent
above $9/4$. Both theorems thus give $\soft(n^{9/4+o(1)}H)$ bit
operations. For products modulo $q$, we perform all exact divisions
over the integers before reducing, so the divisors need not be units
modulo $q$. Ye and Zhang \cite[Appendix~B, Proposition~B.1]{YZ26}
give a uniform algorithm for integer matrix multiplication with the
same exponent, including the cost of constructing the linear maps.

\subsection{Related work}\label{sec:prior}
Numbered citations to results refer to the linked electronic versions.

\paragraph{Normal forms.}
On nonsingular square inputs, the deterministic algorithms of
Storjohann \cite[Theorem~14]{Sto96} for Smith form and of Storjohann
and Labahn \cite[Theorem~12]{SL96} for Hermite form have bit cost
$\soft(n^{\omega+1+o(1)}H)$ in our notation. The latter also produces a
unimodular row multiplier. One source of the extra dimension factor
is the size of a modulus chosen from a full-size minor. Its bit length
can be of order $nH$.

Eberly, Giesbrecht and Villard \cite[Sections~2--4]{EGV} used random
right-hand sides and low-rank perturbations to recover Smith factors
in a Monte Carlo algorithm. Birmpilis, Labahn and Storjohann
\cite[Sections~3--6 and Theorem~22]{BLS20} obtained a Las Vegas
algorithm at matrix multiplication cost. Their algorithm samples
projections of the inverse, extracts several factors at a time and
certifies the result by a unimodularity test. The same authors showed
how to compute a reduced massager and, by a further random perturbation,
both unimodular Smith multipliers \cite[Theorems~19 and~49]{BLS23}.
Our recursion constructs the reduced massager directly, with no
sampling step.

For Hermite form, Birmpilis, Labahn and Storjohann
\cite[Corollary~52]{BLSH} gave a Las Vegas algorithm of bit cost
$\soft(n^3H)$ for nonsingular matrices. Labahn and Storjohann
\cite[Theorems~1 and~2]{LS} achieved the matrix multiplication
bound by computing bases of lattices of integer relations. Their
bound for full column rank also tracks the aspect ratio and the
average column length. Section~\ref{sec:relations} uses their column
recursion with deterministic subroutines. For rectangular matrices
we state the bound in terms of the common dimension bound $n$.

\paragraph{Rank and determinant.}
Storjohann gave Las Vegas algorithms at matrix multiplication cost
for the determinant by high-order lifting \cite[Theorem~59]{Sto05}
and for rank by testing whether a Schur complement vanishes
\cite[Theorems~14 and~15]{Sto09}.
Reuter \cite[Theorem~2]{Reu26} gives a deterministic determinant
algorithm based on the generalized Euclidean algorithm, with a bit
bound governed by multiplying an $n\times n$ matrix by an
$n\times n^2$ matrix. Villard \cite[Theorem~5.1]{Vil26} computes the
characteristic polynomial, hence the determinant, in matrix
multiplication time measured in \emph{ring operations}. Direct reconstruction of an integer
determinant from one modular evaluation may require a modulus
of $\Theta(nH)$ bits. Here the rank computation and the product
of the Smith factors leave only the sign to be determined.

\paragraph{Linear systems.}
For one right-hand side, Storjohann \cite[Theorem~39]{Sto05} gave
a Las Vegas algorithm to decide rational consistency and find a
solution of minimum denominator. Birmpilis, Labahn and Storjohann
\cite[Theorem~22]{BLS19} obtained the deterministic bit bound for a
nonsingular system. Theorem~\ref{thm:apps} gives a deterministic
minimum-denominator solution at arbitrary rank. In the arithmetic
circuit model, Mendelson \cite[Theorem~1.1]{Men26} studies a single
right-hand side with algebraically independent entries and proves
exponent $9/4$ in characteristic zero. That model counts field
operations and requires equality of rational functions.

\paragraph{Fractional parts of inverses.}
Storjohann's outer product adjoint \cite[Section~3]{Sto15} stores
the entries of the inverse modulo integers as a sum of rank-one
fractions. It can be recovered efficiently from suitable Smith
multipliers \cite[Theorem~57]{BLS23}. Li \cite[Theorems~1 and~8]{Li26}
gives a deterministic $\soft(n^3H)$-bit algorithm for the full
rational inverse and the signed determinant. Li's algorithm removes
large cyclic subgroups to recover fractional parts, then selects
columns at increasing precision to recover the integer parts.
The related algorithm for exact QR factorization \cite[Lemma~2]{LiQR} also maintains
pairings between finite abelian groups during projection. We use a
different consequence of the finite group description. Once the
Smith orders of a pivot are known, we can bound the \emph{total}
size of its remaining denominators after scaling. This size will
determine the order of the next integer matrix.

\subsection{How the compression works}\label{sec:overview}
Suppose we have a nonsingular pivot $\mathbf W$ of order $n-\ell$
in an order-$n$ matrix. Its Schur complement has order $\ell$, but
even one entry can have a denominator with $\Theta(nH)$ bits. For instance, take an upper bidiagonal $\mathbf W$ of order $k$ with
diagonal $2^{H-1}$ and superdiagonal $1$, where $H\ge2$. The upper
right entry of $\mathbf W^{-1}$ is $(-1)^{k-1}/2^{k(H-1)}$. A border row $\mathbf e_1^\T$ and
column $\mathbf e_k$ select this entry. Clearing all denominators
by $\det\mathbf W$ can therefore leave a problem on $\ell$ coordinates
at precision $\Theta(nH)$. We charge each large Smith order only once,
however often its denominator occurs.

\paragraph{From cyclic generators to a small matrix.}
Recursively compute the Smith orders $d_i$ of $\mathbf W$ and a
massager. Section~\ref{sec:pair} recovers the coordinates of all
columns of the inverse in a possibly modified generating system,
giving
\[
        \mathbf W^{-1}\equiv
        \sum_i\mathbf f_i\mathbf g_i^\T/d_i\pmod 1 .
\]
The orders form a divisibility chain. Let $\sigma$ be the largest
order below $2^t$, or $1$ if there is none. Multiplication by
$\sigma$ clears all the small orders, and each remaining $d_i$ has
$\log d_i\ge t$. Thus the total number of base-$2^t$ digits needed
for the denominators $d_i/\sigma$ is $O(\log|\det\mathbf W|/t)$.
We take
$b=\lceil\log(2n)\rceil$, $\ell=\lceil n/b\rceil$ and $t=b(H+b^4)$.
Hadamard's bound at height $H+O(b)$ then gives $O(\ell)$ digits.

Lemma~\ref{lem:digits} turns these digits into an integer matrix
$\mathbf J$ of order $O(\ell)$ whose inverse has entries of absolute
value at most two. It also gives short integer matrices $\mathbf L$
and $\mathbf R$ such that
$\sigma\mathbf W^{-1}-\mathbf L\mathbf J^{-1}\mathbf R$ is integral.
This integer difference could still be large. We choose the pivot
by short unimodular shears so that $\|\mathbf W^{-1}\|_2\le 2^{O(t)}$.
For nonsingular input the singular values have product at least one and are
individually at most $n2^H$. Hence at most $\ell$ of them can lie
below $2^{-4t}$. Appendix~\ref{sec:pivot} finds a large subspace of
directions with sufficient gain by a spectral cut and constructs
integer shears from approximate orthonormal bases. With the resulting bound on the pivot inverse we
recover the integer difference exactly modulo an $O(t)$-bit integer.

\paragraph{From the small matrix back to generators.}
Retaining the coordinates of $\mathbf J$ in the Schur complement gives
an integer matrix $\mathbf M$ of order $O(\ell)$ and height $O(t)$.
Section~\ref{sec:schur} expresses the scaled inverse of the transformed
input, modulo integers, as $\mathbf M^{-1}$ between two integer maps.
The right map restricts the domain and the left map may identify
distinct image elements. Consequently the Smith entries of $\mathbf M$
alone do not determine the answer. Section~\ref{sec:maps} handles
both maps with two more small massager computations. Finally
Lemma~\ref{lem:lift} combines the scaled generators with a Smith
decomposition modulo $\sigma^2$. The extra precision separates the
generators that survive scaling from those killed by it.

The pivot call retains the input height up to $O(\log n)$ bits.
The other three calls increase the padded height by a logarithmic
factor but decrease the dimension by the same factor. At any fixed
exponent above $\omega$, the saving from shrinking the pivot call
covers all three smaller calls (Section~\ref{sec:complexity}). For arbitrary rank
the compressed matrix may still be wide or tall. Its \emph{rank}
is $O(\ell)$, which lets us find an exact basis and then the ordered
pivot columns in Section~\ref{sec:rank}.

\section{Finite images and integer arithmetic}\label{sec:tools}

\subsection{Generators and their relations}\label{sec:images}
A rational $a\times c$ matrix $\mathbf Z$ induces a homomorphism from
$\Z^c$ to $(\Q/\Z)^a$. We write its image and its integer annihilator as
\[
 \imf(\mathbf Z)=(\mathbf Z\Z^c+\Z^a)/\Z^a,\qquad
 \imf(\mathbf Z)^\perp
   =\{\mathbf x^\T\in\Z^{1\times a}:\mathbf x^\T\mathbf Z\in\Z^{1\times c}\}.
\]
Congruence modulo $1$ means entrywise equality in $\Q/\Z$. Two finite
subgroups of $(\Q/\Z)^a$ with the same annihilator are equal. Indeed,
after choosing a common denominator $q$, the pairing
$(\mathbf x,\mathbf y/q)\mapsto\mathbf x^\T\mathbf y/q\bmod 1$
is perfect on the two copies of $(\Z/q\Z)^a$. Taking the annihilator
twice recovers the subgroup.

A \emph{representation} of $\imf(\mathbf Z)$ is a pair
$(\mathbf S,\mathbf F)$ with $\mathbf S=\diag(s_1,\ldots,s_m)$ a positive
Smith diagonal and $\mathbf F\in\Z^{a\times m}$ reduced by columns,
$0\le F_{ji}<s_i$, for which
\begin{equation}\label{eq:generators}
 \bigoplus_{i=1}^m\Z/s_i\Z \ \longrightarrow\ \imf(\mathbf Z),\qquad
 \mathbf z\ \longmapsto\ \mathbf F\mathbf S^{-1}\mathbf z\bmod 1
\end{equation}
is an isomorphism. A unit order contributes a zero column and can be
inserted or removed at the beginning. We use the empty list for the
trivial group when the width is immaterial.

For an integer matrix $\mathbf N$, let $\row(\mathbf N)$ be its integer
row span. Injectivity of the map into $(\Q/\Z)^a$ is equivalent to
\begin{equation}\label{eq:onto}
        \row(\mathbf F)+\row(\mathbf S)=\Z^{1\times m}.
\end{equation}
In fact, its kernel is the annihilator of the rows of $\mathbf F$
in the pairing $(\mathbf x,\mathbf z)\mapsto
\mathbf x^\T\mathbf S^{-1}\mathbf z\bmod 1$ on the direct sum.
Equivalently, for each prime $p$, the columns $\mathbf f_i$ with
$p\mid s_i$ must be independent modulo $p$. To see this, reduce the
stack of $\mathbf F$ and $\mathbf S$ modulo $p$. Its rank drops exactly
when $p$ divides the index of its row lattice, and the rows of
$\mathbf S$ already span the coordinates for which $p\nmid s_i$.

For a nonsingular $\mathbf A$ with Smith diagonal $\mathbf S$,
the group $\imf(\mathbf A^{-1})$ has order $|\det\mathbf A|=\det\mathbf S$.
Thus $\mathbf A\mathbf F\mathbf S^{-1}$ integral and \eqref{eq:onto}
suffice for a representation. The latter condition asks precisely for an
integer left inverse of $\mathbf F$ modulo the column orders. These are
the two defining conditions of a Smith massager
\cite[Definition~1]{BLS23}. We include $\mathbf S$ in the returned pair,
as in \cite[Definition~3]{LS}.

For $\mathbf N$ of full column rank and $\mathbf E\in\Z^{a\times m}$
of the same width $m$, the \emph{lattice of integer relations} is
\[
 \rel(\mathbf N,\mathbf E)=
 \{\mathbf x^\T\in\Z^{1\times a}:\mathbf x^\T\mathbf E\in\row(\mathbf N)\}.
\]
In particular, the annihilator of \eqref{eq:generators} is
$\rel(\mathbf S,\mathbf F)$. Since $\mathbf x^\T\mathbf A^{-1}$ is
integral precisely for $\mathbf x^\T\in\row(\mathbf A)$, a massager
gives the identity \cite[Theorem~4]{BLS23}
\begin{equation}\label{eq:rowmass}
 \row(\mathbf A)=\rel(\mathbf S,\mathbf F).
\end{equation}
This identity will let us change the modulus of a system of relations
without computing the unimodular multipliers of the Smith form.

\subsection{Products with unequal entry lengths}\label{sec:products}
Write $\mx{\mathbf A}=\max_{i,j}|A_{ij}|$ (zero for an empty matrix) and
$\norm{\cdot}$ for the Euclidean vector norm or the induced matrix norm.
Let $\bit(z)=1+\lfloor\log\max(1,|z|)\rfloor$,
$\htm(\mathbf A)=\bit(\mx{\mathbf A})$, and let $D_c(\mathbf A)$ and
$D_r(\mathbf A)$ be the sums of the heights of the individual columns
and rows, respectively. We store a diagonal matrix by its diagonal.
For a positive diagonal $\mathbf S$, the operations
$\cmod(\mathbf B,\mathbf S)$ and $\rmod(\mathbf B,\mathbf S)$ reduce the
columns and rows, respectively, to least nonnegative residues.

We use quasilinear integer multiplication, division and extended gcd
\cite[Chs.~1--2]{MCA}. Over $\Z/q\Z$ we multiply integer representatives
and reduce the result. With these conventions, the following three
operations apply to dimensions at most $m$ and any integer
$u\ge\log(2m)$. Each costs $\soft(m^{\omega+o(1)}u)$ bit operations,
apart from the indicated recursive call in the third operation.

\paragraph{Exact product.}
If $D_r(\mathbf X),D_c(\mathbf Y)=O(mu)$, expand the rows of
$\mathbf X$ and the columns of $\mathbf Y$ in signed base-$2^u$ digits.
There are $O(m)$ digit rows and $O(m)$ digit columns in total.
A single matrix multiplication computes all their pairwise dot products.
For each output entry, sum the dot products along digit antidiagonals
and propagate carries. There are $O(m^2)$ dot products to combine, each
of $O(u)$ bits. This is the two-sided version of the digit product
in \cite[Lemma~53]{BLS23}.

\paragraph{Product modulo a diagonal.}
Suppose $D_c(\mathbf X),D_c(\mathbf Y),D_c(\mathbf S)=O(mu)$.
We compute $\cmod(\mathbf X\mathbf Y,\mathbf S)$ as in the setting
of \cite[Theorem~40 and Corollary~41]{LS}. Reduce $\mathbf Y$ first.
For digit $i$ of column $k$ of $\mathbf X$, put the row
$(2^{iu}Y_{kj}\bmod s_j)_j$ in the right operand. The $O(m)$ new rows
cost $\soft(m^2u)$ by modular powering, since the sum of the modulus
lengths is $O(mu)$. The left operand now has short entries and the new
right operand has short total column length. Compute their exact product
and reduce once more. Transposition gives the corresponding rule for
row moduli. In both product rules a taller left operand can be handled
in batches of $m$ rows.

\paragraph{Partial linearization.}
For a nonsingular square input with $D_c(\mathbf A)=O(mu)$, we reduce
a massager computation to one of order $O(m)$ and height $O(u)$
\cite[Theorem~36 and Corollary~37]{BLS23}. Expand each column in
base $2^u$, introduce a variable $x_{j,i}$ for digit $i$ of column $j$,
and impose $x_{j,i+1}=2^u x_{j,i}$. Order the original variables
$x_{j,0}$ first. The auxiliary block $\mathbf U$ is unit triangular,
and substituting for the auxiliary variables gives Schur complement
$\mathbf A$. For off-diagonal blocks $\mathbf B,\mathbf C$, the
enlarged inverse is congruent modulo $1$ to
\[
 \binom{\I}{-\mathbf U^{-1}\mathbf C}\mathbf A^{-1}
       \begin{pmatrix}\I&-\mathbf B\mathbf U^{-1}\end{pmatrix}.
\]
The right factor maps onto the original integer domain. The left factor
has an integer left inverse given by projection onto the original
coordinates. That projection therefore identifies the two images.
Project the generators and drop the extra unit factors. If $D_r(\mathbf A)$
is small instead, transpose the enlargement of $\mathbf A^\T$ \emph{before}
requesting its massager. Its Schur complement is again $\mathbf A$,
so the same projection returns right generators.

\subsection{Modular computations}\label{sec:modular}
Over $\Z/q\Z$ with $q>1$, Storjohann's modular Smith algorithm
\cite[Lemma~7.14 and Corollary~7.15]{Sto} computes a diagonal and
invertible left and right multipliers at order $m$ in
$\soft(m^{\omega+o(1)}\log q)$ bit operations. For an integer lift with
Smith entries $s_i$, the normalized diagonal representatives are
$\gcd(s_i,q)$, with $q$ representing zero. Indeed, reduction of an
integer Smith decomposition preserves invertibility and each $s_i$
generates the same ideal as $\gcd(s_i,q)$. No factorization is needed.

To express $r$ target rows of width $r$ in the span of $N\ge r$
given rows modulo $q$, merge batches of size $r$ in a binary tree.
At each merge, pad to a square of order at most $2r$ and keep at most
$r$ generating rows together with their expressions in the two children.
At the root use the Smith multipliers to reduce each membership problem
to scalar congruences. Propagate the coefficients down the tree, using
one matrix product per edge. The $O(N/r)$ nodes cost
$\soft(Nr^{\omega-1+o(1)}\log q)$ bit operations altogether.

Over a prime field we use rank-revealing elimination
\cite[Algorithm~6 and Propositions~3 and~6]{JPS}, also on transposes,
to select independent rows or columns. For a square nonsingular matrix
the triangular factors give the determinant and inverse within the
same asymptotic cost. From an inverse $\mathbf U$ modulo $p^j$, the
update $\mathbf U(2\I-\mathbf A\mathbf U)$ doubles the precision.
Inversion modulo $p^j$ thus costs $\soft(m^{\omega+o(1)}j\log p)$ bit operations.

When a nonzero $L$-bit integer is \emph{known}, we can find an odd
prime avoiding it in $\soft(L)$ bit operations. Use a sieve, doubling
the search range until it contains $L+1$ odd primes. A range of length
$O(L\log(2L))$ suffices. Indeed, each prime contributes
a factor of at most $2j$ to $\binom{2j}{j}$ by the factorial valuation
formula. Since $\binom{2j}{j}\ge 2^{2j}/(2j+1)$, there are
$\Omega(j/\log(2j))$ primes up to $2j$. Form the product of the
selected primes by a balanced tree and propagate
remainders down the tree \cite[Ch.~2]{MCA}. At least one remainder is
nonzero. In the Smith recursion we apply this test to products of
\emph{already computed} orders.

\section{Compressing a Schur complement}\label{sec:recursion}

We want to eliminate a large block while retaining the generators of
the image of the inverse modulo integers. We first give an exact
compression, allowing rectangular inputs so that the same construction
can later be used for rank. We then specialize to nonsingular matrices
and account for all recursive calls.

At a node of dimension bound $n$ and entry height bound $H$, set
\begin{equation}\label{eq:parameters}
 b=\lceil\log(2n)\rceil,\qquad \ell=\lceil n/b\rceil,\qquad
 h=H+b^4,\qquad t=bh .
\end{equation}
We remove $\ell$ coordinates from the large recursive call. With $t$
bits per digit, the total number of digits needed for the large
denominators will be $O(\ell)$. The additive term in $h$ absorbs the
height increase along the large branch.

\subsection{An integer matrix for the remaining system}\label{sec:schur}
For an input $\mathbf A$ with both dimensions at most $n$,
Proposition~\ref{prop:pivot} gives integral unimodular shears
$\mathbf X,\mathbf Y$ with $O(b)$-bit entries and an order-$k$ pivot
$\mathbf W$ such that
\begin{equation}\label{eq:block}
 \mathbf A_0=\mathbf Y\mathbf A\mathbf X=
 \begin{bmatrix}\mathbf W&\mathbf B\\ \mathbf C&\mathbf D\end{bmatrix},
 \qquad \norm{\mathbf W^{-1}}\le 2^{O(t)} .
\end{equation}
Here $0\le\rk\mathbf A-k\le\ell$. For nonsingular input of order $n$
we prescribe $k=n-\ell$. Since $\lceil4nh/\ell\rceil\le4t$, finding
the shears costs $\soft(n^{\omega+o(1)}t)$ bit operations. Every block in
\eqref{eq:block} has height at most $H+O(b)$. We use the inverse bound to pass from a congruence modulo $1$ to an
exact equality. For $k=0$ take $\sigma=1$, $a=0$ and
$\mathbf M=\mathbf A_0$ directly, with the empty determinant equal to $1$.

\paragraph{Separating small and large denominators.}
Suppose the recursive call on $\mathbf W$ has supplied its Smith diagonal
$\mathbf S_W=\diag(d_i)$ and a massager. Lemma~\ref{lem:pair} converts them into an outer
product adjoint, possibly changing the generators, so that
\[
 \mathbf W^{-1}\equiv
 \mathbf F_W\mathbf S_W^{-1}\mathbf G_W
 =\sum_i\mathbf f_i\mathbf g_i^\T/d_i\pmod1 ,
\]
where $\mathbf f_i$ is column $i$ of $\mathbf F_W$ and $\mathbf g_i^\T$
is row $i$ of $\mathbf G_W$. Set
\[
                  \sigma=\max\big(\{1\}\cup\{d_i:d_i<2^t\}\big).
\]
By the divisibility chain, $d_i\mid\sigma$ for $d_i\le\sigma$ and
$\sigma\mid d_i$ otherwise. Scaling by $\sigma$ kills the first terms
modulo $1$. Each surviving order contributes at least $t$ to
$\log|\det\mathbf W|$. Counting also its leading digit, we obtain
\[
 \sum_{d_i>\sigma}\left(1+\left\lfloor\frac{\log(d_i/\sigma)}{t}\right\rfloor\right)
 \le \frac{2\log|\det\mathbf W|}{t}=O(\ell),
\]
by $d_i\ge2^t$ in the sum and Hadamard's bound at height $H+O(b)$.

\paragraph{Recovering the integer part.}
For $d_i>\sigma$, reduce $\mathbf f_i,\mathbf g_i$ modulo $d_i/\sigma$
and apply Lemma~\ref{lem:digits}. Concatenate left factors horizontally
and right factors vertically, with the central factors on a block diagonal.
This gives
\begin{equation}\label{eq:key}
 \sigma\mathbf W^{-1}=\mathbf K+\mathbf L\mathbf J^{-1}\mathbf R,\qquad
 \mathbf K\text{ integral},\quad
 \mathbf J\in\Z^{a\times a},\quad \mx{\mathbf J^{-1}}\le2 .
\end{equation}
Here $a=O(\ell)$ and $\mathbf L,\mathbf R$ have sizes $k\times a,a\times k$.
The congruence from the lemma leaves an integer difference bounded by
\[
 \mx{\mathbf K}\le
 \sigma\norm{\mathbf W^{-1}}+2a^2(a+1)^2 2^{2t}.
\]
By Proposition~\ref{prop:pivot} the right side is at most $2^{O(t)}$.
Choose a prime $p$ avoiding $\prod_i d_i=|\det\mathbf W|$. It also
avoids $\det\mathbf J=\prod_{d_i>\sigma}(d_i/\sigma)$. Thus both inverses
in \eqref{eq:key} exist modulo powers of $p$. Take a power larger than
twice the displayed bound, using $2^{4t}(2n)^{32}$ for the norm.
The centered residue of $\sigma\mathbf W^{-1}-\mathbf L\mathbf J^{-1}
\mathbf R$ is then exactly $\mathbf K$. The modulus has $O(t)$ bits
and the conversion, including the two modular inversions, takes
$\soft(n^{\omega+o(1)}t)$ bit operations.

\paragraph{Compression.}
Form the integer matrix
\begin{equation}\label{eq:small}
 \mathbf M=
 \begin{bmatrix}
 \mathbf J & \mathbf R\mathbf B\\
 \mathbf C\mathbf L & \sigma\mathbf D-\mathbf C\mathbf K\mathbf B
 \end{bmatrix}.
\end{equation}
Its Schur complement at $\mathbf J$ is
\[
  \sigma\mathbf D-\mathbf C(\mathbf K+\mathbf L\mathbf J^{-1}\mathbf R)\mathbf B
  =\sigma(\mathbf D-\mathbf C\mathbf W^{-1}\mathbf B).
\]
Comparing the ranks before and after the two eliminations gives
\begin{equation}\label{eq:rank}
             \rk\mathbf M=a+\rk\mathbf A_0-k .
\end{equation}
The construction costs $\soft(n^{\omega+o(1)}t)$ bit operations once the
massager of $\mathbf W$ is given. For rectangular inputs the dimensions
of $\mathbf M$ may still be large, but its rank is at most $a+\ell$.
When $a=0$, omit the auxiliary rows and columns.

\paragraph{Recovery maps.}
For nonsingular input $\mathbf M$ is nonsingular of order $m=a+\ell$.
Block inversion gives
\begin{equation}\label{eq:inv}
 \sigma\mathbf A_0^{-1}=
 \begin{bmatrix}\mathbf K&0\\0&0\end{bmatrix}
 +\underbrace{\begin{bmatrix}\mathbf L&-\mathbf K\mathbf B\\0&\sigma\I\end{bmatrix}}_{\mathbf P_0}
 \mathbf M^{-1}
 \underbrace{\begin{bmatrix}\mathbf R&0\\-\mathbf C\mathbf K&\sigma\I\end{bmatrix}}_{\mathbf Q_0}.
\end{equation}
To verify the identity, put $\mathbf D'=\mathbf D-\mathbf C\mathbf W^{-1}\mathbf B$.
The block inverse of $\mathbf M$ is
\[
  \begin{bmatrix}\mathbf J^{-1}&0\\0&0\end{bmatrix}
  +\binom{-\mathbf J^{-1}\mathbf R\mathbf B}{\I}
   (\sigma\mathbf D')^{-1}
   \begin{pmatrix}-\mathbf C\mathbf L\mathbf J^{-1}&\I\end{pmatrix}.
\]
Under the two maps, the first summand completes $\mathbf K$ to
$\sigma\mathbf W^{-1}$. By \eqref{eq:key} the two outer factors of the
second summand become $\sigma\binom{-\mathbf W^{-1}\mathbf B}{\I}$
and $\sigma\begin{pmatrix}-\mathbf C\mathbf W^{-1}&\I\end{pmatrix}$,
as required by the block inverse of $\mathbf A_0$.
All entries of $\mathbf M,\mathbf P_0,\mathbf Q_0$ have $O(t)$ bits.

\paragraph{Why both maps matter.}\label{sec:example}
Take $\mathbf A_0=\left[\begin{smallmatrix}2&0&0\\0&30&2\\0&4&8\end{smallmatrix}\right]$
and $\mathbf W=\diag(2,30)$. To exhibit both maps on a small input, fix $t=2$ independently of
\eqref{eq:parameters}.
Then $\sigma=2$, and the remaining denominator $15$ has two base-four
digits. With $\mathbf e_i$ denoting a coordinate vector, take
$\mathbf K=\diag(1,0)$,
$\mathbf L=\mathbf e_2\mathbf e_2^\T$ and $\mathbf R=\mathbf e_1\mathbf e_2^\T$.
For $\mathbf J=\left[\begin{smallmatrix}4&3\\-1&3\end{smallmatrix}\right]$
we have $(\mathbf J^{-1})_{21}=1/15$, so \eqref{eq:key} holds.
Equations~\eqref{eq:small} and~\eqref{eq:inv} now give
\[
 \mathbf M=\begin{bmatrix}4&3&2\\-1&3&0\\0&4&16\end{bmatrix},\quad
 \mathbf P_0=\diag(0,1,2),\quad
 \mathbf Q_0=\begin{bmatrix}0&1&0\\0&0&0\\0&0&2\end{bmatrix}.
\]
Modulo $1$, $\mathbf M^{-1}\equiv(226,230,15)^\T(108,200,1)/232$.
The right map replaces the row by $(0,108,2)$, of content $2$.
Since $\gcd(226,230,15)=1$, the image order drops from $232$ to $116$.
The left map replaces the column by $(0,230,30)^\T$, also of content
$2$. The resulting order is $232/\gcd(232,4)=58$. Thus the scaled orders are $(1,1,58)$. The Smith diagonal
of $\mathbf A_0$ modulo four is $(2,2,4)$, where $4$ denotes zero.
The missing factors are the gcds with $\sigma=2$, namely $(2,2,2)$.
Lemma~\ref{lem:lift} therefore recovers $(2,2,116)$. For example, a massager has columns $\mathbf e_1,\mathbf e_3,(0,1,43)^\T$.
The third column maps under $\mathbf A_0$ to $(0,116,348)^\T$,
and the three columns form a unimodular matrix.

\subsection{Recursive calls and bit complexity}\label{sec:complexity}

Each of the maps in \eqref{eq:inv} can shrink the group, as in the
example. Section~\ref{sec:recover} computes the image after both maps
and then reverses the scaling. The calls it makes are counted below.
\begin{proof}[Proof of Theorem~\ref{thm:main}]
For bounded order compute the determinant by expansion and use modular
Smith with modulus $2|\det\mathbf A|$. All factors divide this modulus,
so the reduced right multiplier is a massager by \eqref{eq:onto}.

For larger orders, recurse on $\mathbf W$, construct $\mathbf M$ by
Section~\ref{sec:schur}, and recurse on $\mathbf M$.
Use Lemma~\ref{lem:pair} on the latter answer to obtain
$\mathbf M^{-1}\equiv\mathbf F_M\mathbf S_M^{-1}\mathbf G_M\pmod1$.
By \eqref{eq:inv}, the scaled image is $\imf(\mathbf P\mathbf S_M^{-1}\mathbf Q)$ with
\[
 \mathbf P=\cmod(\mathbf P_0\mathbf F_M,\mathbf S_M),\qquad
 \mathbf Q=\rmod(\mathbf G_M\mathbf Q_0,\mathbf S_M).
\]
Hadamard gives $D_c(\mathbf S_M)=O(mt)$.
Lemma~\ref{lem:restrict} computes the image generators by two further
massager calls with total row or column length $O(mt)$ each. Expand these
inputs as in Section~\ref{sec:products} before recursing. Lemma~\ref{lem:lift}
then recovers a massager of $\mathbf A_0$. Multiply its columns by
$\mathbf X$ and reduce by their orders, since
$\mathbf A^{-1}=\mathbf X\mathbf A_0^{-1}\mathbf Y$ and $\mathbf Y$ is unimodular.
The input to each recursive call is nonsingular. Lemmas~\ref{lem:pair}
and~\ref{lem:lift} make no massager calls. Lemma~\ref{lem:restrict}
specifies its two calls explicitly. The table includes the expansion
of their inputs, so induction only needs the maximum-height version of
the theorem.

\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Input & Calls & Order & Entry bit length\\
\midrule
Pivot $\mathbf W$ & 1 & $n-\ell$ & $H+O(b)$\\
Compressed matrix $\mathbf M$ & 1 & $O(n/b)$ & $O(bh)$\\
Two bases after partial linearization & 2 & $O(n/b)$ & $O(bh)$\\
\bottomrule
\end{tabular}
\end{center}

Above a constant threshold all orders decrease. Fix any
$\varepsilon>0$ throughout the recursion. The work outside the calls
is $O(n^{\omega+\varepsilon}h\log^d(2nh))$ for some fixed $d$.
Use induction with weight $n^{\omega+\varepsilon}h\log^{d+2}(2nh)$,
recomputing $b,h$ at each child. For the pivot the padded height
ratio is at most $1+O(b^{-3})$ and the order ratio is at most $1-1/b$.
Thus the logarithmic factor does not grow and the relative weight is at most
$1-\Omega(1/b)$. The other three children together have relative
weight $O(b^{1-\omega-\varepsilon})=o(1/b)$ since $\omega\ge2$.
The remaining $\Omega(1/b)$ fraction pays for the work at the node.
Increasing the induction constant covers bounded orders. As
$\varepsilon$ was arbitrary, the cost is $\soft(n^{\omega+o(1)}H)$.
Finally choose $u=\lceil D_c(\mathbf A)/n\rceil+b$ or
$u=\lceil D_r(\mathbf A)/n\rceil+b$ and use partial linearization
once at the root. This proves both average-length bounds.
\end{proof}

\section{Representing the inverse modulo integers}\label{sec:pair}

A massager specifies $\imf(\mathbf A^{-1})$, but a right
multiplication can select a proper subgroup. To track it we need
the coordinates of the inverse columns, that is, a matrix $\mathbf G$
satisfying
\begin{equation}\label{eq:opa}
  \mathbf A^{-1}\equiv\mathbf F\mathbf S^{-1}\mathbf G\pmod1 .
\end{equation}
Multiplying by $s_n$ gives Storjohann's \emph{outer product adjoint}
\cite[Definition~3.3]{Sto15}. For unimodular Smith multipliers with
$\mathbf A\mathbf V=\mathbf U\mathbf S$, one may reduce $\mathbf V$
by columns and $\mathbf U^{-1}$ by rows
\cite[Lemma~56 and Theorem~57]{BLS23}. We start with $\mathbf A$ and
a massager, allowing its columns to change as we recover $\mathbf G$.

We process groups of decreasing order bit length. When the current
precision is low, the terms already recovered may have very long
denominators. A digit expansion lets us subtract those terms using short
integers at the current precision.

\subsection{A bounded representation of one fraction}
We encode one denominator by a sparse matrix with a bounded inverse.

\begin{lemma}[Digit expansion]\label{lem:digits}
Let $\rho=2^t$, $t\ge1$, and let $d>1$ have $\lambda$ base-$\rho$ digits.
For $\mathbf f\in[0,d)^a\cap\Z^a$ and $\mathbf g\in[0,d)^c\cap\Z^c$ one
can compute integral matrices of sizes $a\times\lambda$,
$\lambda\times\lambda$ and $\lambda\times c$ such that
\[
 \mathbf L_d\mathbf J_d^{-1}\mathbf R_d
 \equiv\mathbf f\mathbf g^\T/d\pmod1,\quad
 \det\mathbf J_d=d,\quad \mx{\mathbf J_d^{-1}}\le2.
\]
All three matrices have entries of magnitude at most $(\lambda+1)\rho$.
With $\mathbf J_d$ stored by its nonzero entries, the cost is
$\soft((1+a+c)\lambda t)$ bit operations.
\end{lemma}
\begin{proof}
Index digits from zero and write $d=\sum_i \delta_i\rho^i$.
In this proof the coordinate vectors are also numbered from zero.
Take the columns $\rho\mathbf e_i-\mathbf e_{i+1}$ for $i<\lambda-1$
followed by $(\delta_i)_i$ to form $\mathbf J_d$. Expanding in the last
column gives determinant $d$. For $\mathbf J_d\mathbf x=\mathbf y$ put
$\xi=x_{\lambda-1}$. Then
\[
 \xi=d^{-1}\sum_i\rho^iy_i,\qquad
 x_j=\rho^{-j-1}\sum_{i=0}^j\rho^i(y_i-\delta_i\xi)\quad(j<\lambda-1).
\]
For a unit coordinate vector $\mathbf y$ these give $|\xi|\le1$ and
$|x_j|\le2$. Back substitution for integral $\mathbf y$ gives
$x_j\equiv\lfloor d/\rho^{j+1}\rfloor\xi\pmod1$.
In column $i$ of $\mathbf R_d$ put the digits of $g_i$, least
significant first. The last row of $\mathbf J_d^{-1}\mathbf R_d$
is exactly $\mathbf g^\T/d$.

For each entry $z$ of $\mathbf f$, take the first $\lambda-1$ fractional
digits of $z/d$ and define the final coefficient by
\[
 \frac{\lfloor\rho^{\lambda-1}z/d\rfloor}{\rho^{\lambda-1}}
 =\sum_{j<\lambda-1}\frac{c_j}{\rho^{j+1}},\qquad
 c_{\lambda-1}=z-\sum_{j<\lambda-1}c_j
                 \left\lfloor d/\rho^{j+1}\right\rfloor .
\]
After multiplication by $d$ the first truncation loses less than
$d/\rho^{\lambda-1}<\rho$. The floors lose at most $\sum_{j<\lambda-1}c_j$.
Hence $0\le c_{\lambda-1}<(\lambda+1)\rho$. Use $(c_j)_j$ as the
corresponding row of $\mathbf L_d$. Its product with $\mathbf x$ is
congruent to $z\xi$ modulo $1$, proving the desired congruence.

The subtraction defining $c_{\lambda-1}$ appears to involve $\lambda-1$
long integers. Instead write the sum as
$\sum_{\nu\ge0}\rho^\nu\sum_j c_j\delta_{j+1+\nu}$, with $j<\lambda-1$
and out-of-range digits zero. One convolution with the $c_j$ reversed
computes the inner sums, using $2t+O(\log(2\lambda))$ bits per coefficient.
Packing the coefficients at this spacing reduces the convolution to
one integer multiplication. A carry pass in base $\rho$ recovers the
sum within the same bound. When $\lambda=1$ the sum is empty,
$\mathbf J_d=[d]$ and the last coefficient is $z$.
\end{proof}

\subsection{Queries at variable precision}\label{sec:queries}
The following form of double-plus-one lifting
\cite[Section~3, Theorem~5]{PS12} uses the tradeoff between the number
of right-hand sides and precision in \cite[Corollary~7]{BLS19}.
The bounded high-order residue is used in \cite[Section~2.2]{BLS20}
and, for queries of individual rows and columns, in
\cite[Lemma~9]{Li26}. We give the bounds here for the batches used below.

\begin{lemma}[Inverse queries]\label{lem:queries}
Let $\mathbf A$ be nonsingular of order $n$, let
$u\ge\htm(\mathbf A)+\log(2n)$ be an integer, and suppose that
$p\nmid\det\mathbf A$ is a given prime with $\log p=O(u)$.
In $\soft(n^{\omega+o(1)}u)$ bit operations we can compute a power $q_*$ of $p$
of bit length $O(nu)$ and an integer matrix $\mathbf E_*$ of height
$O(u)$ such that $\mathbf Z=\mathbf A^{-1}\mathbf E_*$ satisfies
\begin{equation}\label{eq:bounded}
 \mx{\mathbf Z}\le2,\qquad
 q_*\mathbf Z\equiv\mathbf A^{-1}\pmod1,\qquad
 \imf(\mathbf Z)=\imf(\mathbf A^{-1}).
\end{equation}
For $v\ge u$ and $rv=O(nu)$, let $\mathbf V\in\Z^{r\times n}$ have
$O(v)$-bit entries. Within the same cost per query we can compute
$\mathbf V\mathbf Z$ or $\mathbf V\mathbf A^{-1}$ modulo any $O(v)$-bit
power of $p$. The same guarantee holds for $\mathbf A^{-1}\mathbf V^\T$.
\end{lemma}

\begin{proof}
Let $q_0$ be the least power of $p$ above $64n^2 2^u$, so $\log q_0=O(u)$. Start with the centered inverse
$\mathbf U^{(0)}$ modulo $q_0$ and maintain
\[
 \I-\mathbf A\mathbf U^{(j)}=q_j\mathbf E^{(j)} .
\]
For one step abbreviate the current values by $\mathbf U,\mathbf E,q$.
Take $\mathbf B_j$ to be the centered residue of
$\mathbf U^{(0)}\mathbf E^2$ modulo $q_0$. Use
\begin{equation}\label{eq:lift}
 \begin{aligned}
 q_{j+1}&=q^2q_0,&
 \mathbf E^{(j+1)}&=(\mathbf E^2-\mathbf A\mathbf B_j)/q_0,\\
 \mathbf U^{(j+1)}&=\mathbf U(\I+q\mathbf E)+q^2\mathbf B_j .
 \end{aligned}
\end{equation}
Multiplication by $\mathbf A$ verifies the invariant.
Only the short matrices $\mathbf E^{(j)},\mathbf B_j$ and the initial
inverse are stored. Inductively $\mx{\mathbf E}\le2n2^u$ and
$\mx{\mathbf U}\le q$. Indeed the next bounds on $\mx{\mathbf E^{(j+1)}}$
and $\mx{\mathbf U^{(j+1)}}/q_{j+1}$ are respectively
$n(2n2^u)^2/q_0+n2^u/2$ and $1/(qq_0)+2n^2 2^u/q_0+1/2$.

Stop at the first $j$ for which $q_j>2^{nu+1}$. Since
$q_j=q_0^{2^{j+1}-1}$ this takes $O(\log(2n))$ steps and
$\log q_j=O(nu)$. Set $q_*=q_j$ and $\mathbf E_*=\mathbf E^{(j)}$.
Hadamard's bound on cofactors and $|\det\mathbf A|\ge1$ give
$\mx{\mathbf A^{-1}}\le 2^{nu}$. Consequently
\[
  \mathbf Z=(\mathbf A^{-1}-\mathbf U^{(j)})/q_*
\]
has maximum entry at most $2$ in absolute value. Since $\mathbf E_*$
is integral, $\imf(\mathbf Z)\subseteq\imf(\mathbf A^{-1})$. The
congruence in \eqref{eq:bounded} gives the reverse inclusion because
$\imf(\mathbf Z)$ is closed under multiplication by $q_*$.

To compute a right product, run \eqref{eq:lift} to the requested
modulus, stopping once the lifting modulus is a multiple of it. To
evaluate $\mathbf U^{(j+1)}\mathbf C'$ pass
$(\I+q\mathbf E)\mathbf C'$ to the preceding level and add
$q^2\mathbf B_j\mathbf C'$ on return. The base case multiplies by
$\mathbf U^{(0)}$. Keep the full requested modulus throughout. With
$\mathbf C'=\mathbf V^\T$ the result is $\mathbf A^{-1}\mathbf V^\T$
modulo that power. Applying the same procedure to $\mathbf A^\T$ and
transposing the result gives $\mathbf V\mathbf A^{-1}$.
A final multiplication by the stored $\mathbf E_*$ for the original
$\mathbf A$ gives $\mathbf V\mathbf Z$.

At every level first multiply by the short matrix $\mathbf E$ or
$\mathbf B_j$, then apply the scalar power of $q$ and reduce. The
$r$ columns have total column length $O(rv)=O(nu)$, so Section~\ref{sec:products} applies with budget $u$.
The scalar work costs $\soft(nrv)$ per level. There are
$O(\log(2n))$ levels since $v=O(nu)$ for a nonempty query.
\end{proof}

\subsection{Recovering the row coefficients}
\begin{lemma}[From generators to an outer product adjoint]\label{lem:pair}
Given a nonsingular matrix $\mathbf A$ of order $n$ and a reduced
massager of $\mathbf A$, set
$u\ge\htm(\mathbf A)+\log(2n)$. One can obtain a possibly changed
massager $(\mathbf S,\mathbf F)$ and a row-reduced $\mathbf G$ such that
\[
                 \mathbf A^{-1}\equiv\mathbf F\mathbf S^{-1}\mathbf G\pmod1
\]
in $\soft(n^{\omega+o(1)}u)$ deterministic bit operations.
\end{lemma}
\begin{proof}
Choose a prime $p$ avoiding the known integer $\prod_i s_i$,
which has $O(nu)$ bits by Hadamard's bound. Section~\ref{sec:modular}
gives $\log p=O(\log(2nu))=O(u)$. Apply Lemma~\ref{lem:queries}.
We first recover row coefficients for $\mathbf Z$ in \eqref{eq:bounded}.
The final multiplication by $q_*$ will give the coefficients for
$\mathbf A^{-1}$.
Group nonunit orders by bit lengths in $[1,u],(u,2u],(2u,4u],\ldots$
and process the groups from largest to smallest. For the current group
$\mathcal B$ with $r$ members and upper endpoint $v$, we have
$rv=O(nu)$ since $\sum_i\bit(s_i)=O(nu)$.
Write the current representation modulo $1$ as
\[
 \mathbf Z\equiv\mathbf Z_+
  +\mathbf F_{\mathcal B}\mathbf S_{\mathcal B}^{-1}\mathbf G_{\mathcal B}
  +\mathbf F_-\mathbf S_-^{-1}\mathbf G_- .
\]
Here $\mathbf Z_+$ collects the known terms. Subscripts select columns
of $\mathbf F$, orders of $\mathbf S$ and rows of $\mathbf G$.
The minus subscript denotes smaller groups. Initially $\mathbf Z_+=0$
and the two unknown coefficient blocks exist by \eqref{eq:bounded}.
We maintain this representation as each group is recovered.

\smallskip\noindent
\emph{Eliminating a group.} By \eqref{eq:onto} choose $\mathbf V\in\Z^{r\times n}$ with
$\mathbf V\mathbf F_{\mathcal B}\equiv\I_r$ columnwise modulo
$\mathbf S_{\mathcal B}$. Express the unit rows in the rows of
$\mathbf F_{\mathcal B},\mathbf S_{\mathcal B}$ modulo the largest
current order. This takes $\soft(nr^{\omega-1+o(1)}v)$ bit operations and gives
$\mx{\mathbf V}<2^v$. Since each smaller order divides every current
one, $\mathbf S_{\mathcal B}\mathbf V(\mathbf Z-\mathbf Z_+)$ is integral.
Set
\begin{align*}
 \widehat{\mathbf G}_{\mathcal B}
   &=\rmod\big(\mathbf S_{\mathcal B}\mathbf V(\mathbf Z-\mathbf Z_+),
                         \mathbf S_{\mathcal B}\big),\\
 \widehat{\mathbf F}_-
   &=\cmod\big(\mathbf F_--\mathbf F_{\mathcal B}(\mathbf V\mathbf F_-),
                         \mathbf S_-\big).
\end{align*}
Indeed $\widehat{\mathbf G}_{\mathcal B}-\mathbf G_{\mathcal B}$
equals $\mathbf S_{\mathcal B}\mathbf V\mathbf F_-\mathbf S_-^{-1}\mathbf G_-$
modulo the row orders. After multiplication by
$\mathbf F_{\mathcal B}\mathbf S_{\mathcal B}^{-1}$ the added term cancels
the change to the smaller terms modulo $1$. The new generators are still
independent since subtracting multiples of $(s_i/s_j)(\mathbf f_i/s_i)$
from a generator of order $s_j$ is an invertible triangular change.
Compute $\mathbf V\mathbf F_-$ exactly, using $D_r(\mathbf V)=O(rv)$,
and reduce its columns modulo $\mathbf S_-$ \emph{before} multiplying
by $\mathbf F_{\mathcal B}$. This reduction restores total column
length $O(nu)$ even if $v$ is large. It does not change the final
residues, so the column-modular product in Section~\ref{sec:products}
completes the update.

\smallskip\noindent
\emph{Computing the new rows.} To evaluate the formula for
$\widehat{\mathbf G}_{\mathcal B}$, replace $\mathbf Z_+$ modulo $1$ by
$\mathbf L\mathbf J^{-1}\mathbf R$ using Lemma~\ref{lem:digits} at $t=v$.
All processed orders have more than $v$ bits, so $\mathbf J$ has order
$a=O(nu/v)$. The integral matrix
\[
  \mathbf S_{\mathcal B}\mathbf V\mathbf Z-
  \mathbf S_{\mathcal B}(\mathbf V\mathbf L)\mathbf J^{-1}\mathbf R
\]
has the same row residues and maximum entry at most
$2^{2v}n(2+2a^2(a+1)^2 2^{2v})$ in absolute value.
Recover it by centering modulo a power of $p$ exceeding twice this bound.
The first term uses Lemma~\ref{lem:queries} with the current $r,v$.
In the second, $\det\mathbf J$
is a unit modulo $p$. Form $\mathbf V\mathbf L$ first and multiply by
$\mathbf R$ last. Tiling at width $\max(r,a)=O(nu/v)$ costs
$\soft(n(nu/v)^{\omega-1+o(1)}v)$ bit operations. Since $v\ge u$
and $\omega\ge2$, this is $\soft(n^{\omega+o(1)}u)$.
There are $O(\log(2n))$ groups.
Finally multiply the recovered rows by $q_*$ modulo their individual
orders, setting the rows for unit orders to zero. Equation~\eqref{eq:bounded}
now gives \eqref{eq:opa}.
\end{proof}

\begin{corollary}[Outer product adjoint]\label{cor:outer}
For nonsingular $\mathbf A$ of order $n$ and height at most $H$, one
can compute the Smith diagonal $\mathbf S$ and reduced factors
$\mathbf F,\mathbf G$ in \eqref{eq:opa} deterministically in
$\soft(n^{\omega+o(1)}H)$ bit operations.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:main} and then Lemma~\ref{lem:pair} with
$u=H+\lceil\log(2n)\rceil$.
\end{proof}

\section{Recovering the Smith generators}\label{sec:recover}

Equation~\eqref{eq:inv} leaves two tasks. First find the image after
both integer maps have acted. Then lift its cyclic generators through
multiplication by $\sigma$.

\subsection{Changing the row lattice}\label{sec:slice}
For a diagonal modulus, we need to pass from a collection of rows
to a basis of the subgroup they generate, retaining enough information
to express each original row. The following is the part of the
diagonal-modulus Hermite algorithm of Labahn and Storjohann
\cite[Theorems~20 and~33]{LS} that we use.

\begin{lemma}[A row lattice modulo a Smith diagonal]\label{lem:slice}
Let $\mathbf S$ be a Smith diagonal of order $m$ with
$D_c(\mathbf S)=O(mu)$, where $u\ge\log(2m)$. Suppose
$\mathbf B\in\Z^{n_0\times m}$ is reduced columnwise modulo $\mathbf S$.
In $\soft((n_0+m)m^{\omega-1+o(1)}u)$ bit operations one can deterministically
compute nonsingular $\mathbf T,\mathbf N\in\Z^{m\times m}$ and
$\mathbf E\in\Z^{n_0\times m}$ satisfying
\begin{equation}\label{eq:slice}
 \begin{aligned}
 \row(\mathbf T)&=\row(\mathbf B)+\row(\mathbf S),\\
 \mathbf N&=\mathbf U\mathbf S\mathbf T^{-1}
        &&\text{for some unimodular $\mathbf U$},\\
 \mathbf B+\mathbf E\mathbf T&\equiv0\pmod{\row(\mathbf S)}
        &&\text{row by row}.
 \end{aligned}
\end{equation}
Each returned matrix has total column length $O(mu)$. The algorithm
need not return $\mathbf U$.
\end{lemma}

\begin{proof}
Take $\mathbf T$ to be the Hermite basis of the sum. In the block
Hermite computation of \cite[Theorem~33, part~2]{LS}, the input and
output have the respective shapes
\[
 \begin{bmatrix}
  \mathbf T&0&\I_m\\ \mathbf B&\I_{n_0}&0\\ \mathbf S&0&0
 \end{bmatrix}
 \quad\longmapsto\quad
 \begin{bmatrix}
  \mathbf T&0&*\\ 0&\I_{n_0}&\mathbf E\\ 0&0&\mathbf N
 \end{bmatrix}.
\]
Only the blocks $\mathbf E$ and $\mathbf N$ are requested in this
second computation. In particular, the order-$n_0$ identity is implicit.
Eliminating the first column block gives
$\row(\mathbf N)=\row(\mathbf S\mathbf T^{-1})$ and
$\mathbf E\equiv-\mathbf B\mathbf T^{-1}\pmod{\row(\mathbf N)}$.
These are precisely the last two identities. The columns of $\mathbf T$
are bounded by their pivots, and the last columns of the output by the
pivots of $\mathbf N$. Their total heights are $O(m+\log\det\mathbf S)$
since $|\det\mathbf T\det\mathbf N|=\det\mathbf S$. The cost bound is
that of the two parts of the cited theorem. Appendix~\ref{sec:alternative}
also proves the lemma directly, using only a single-modulus Hermite
routine and modular Smith computations.
\end{proof}

Multiplying the first identity by $\mathbf T^{-1}$ on the right gives
$\row(\mathbf E)+\row(\mathbf N)=\Z^{1\times m}$. Moreover
\begin{equation}\label{eq:relations}
 \rel(\mathbf S,\mathbf B)=\rel(\mathbf N,\mathbf E)
   =\rel(\mathbf D,\cmod(\mathbf E\mathbf V,\mathbf D)),
\end{equation}
where $(\mathbf D,\mathbf V)$ is a massager of $\mathbf N$.
The first equality follows by replacing $\mathbf B\mathbf T^{-1}$ by
$-\mathbf E$ modulo $\row(\mathbf N)$, and the second uses
$\row(\mathbf N)=\rel(\mathbf D,\mathbf V)$. To check surjectivity, consider the map
$\mathbf z^\T\mapsto\mathbf z^\T\mathbf V\bmod\row(\mathbf D)$.
It is onto by \eqref{eq:onto}, with kernel $\row(\mathbf N)$
by \eqref{eq:rowmass}. Since the rows of $\mathbf E$ generate modulo
this kernel, the last pair in \eqref{eq:relations} satisfies \eqref{eq:onto}.

\subsection{The two maps}\label{sec:maps}
Write $\mathbf S=\diag(s_1,\dots,s_m)$. In
$\mathbf P\mathbf S^{-1}\mathbf Q$, the right map selects a subgroup
of $\bigoplus_i\Z/s_i\Z$ and the left map can have a kernel on it.
We compute the first subgroup by its generators and the second image
by its annihilator. Li's exact QR algorithm uses a related pair of
restrictions for a single cyclic subgroup and its annihilator
\cite[Section~3.5 and Lemma~2]{LiQR}. Here both maps can involve
many generators at once.

\begin{lemma}[Image under two integer maps]\label{lem:restrict}
Let $\mathbf S$ be a Smith diagonal of order $m$ with $D_c(\mathbf S)=O(mu)$,
$u\ge\log(2(n+m))$. Let $\mathbf P,\mathbf Q$ have sizes
$a_1\times m,m\times a_2$ with $a_1,a_2\le n$, reduced by columns and
rows respectively modulo $\mathbf S$. One can compute a representation of
$\imf(\mathbf P\mathbf S^{-1}\mathbf Q)$ of width $m$ using two nonsingular massager
calls of order $m$, one with total row length $O(mu)$ and one with total
column length $O(mu)$, and $\soft((n+m)^{\omega+o(1)}u)$ other bit operations.
\end{lemma}
\begin{proof}
\emph{Right map.} Apply \eqref{eq:slice} to $\mathbf B=\mathbf Q^\T$.
Since $\mathbf T^\T\Z^m=\mathbf Q\Z^{a_2}+\mathbf S\Z^m$,
\[
 \imf(\mathbf P\mathbf S^{-1}\mathbf Q)
 =\imf(\mathbf P\mathbf S^{-1}\mathbf T^\T)
 =\imf(\mathbf P\mathbf U^\T\mathbf N^{-\T}).
\]
Obtain a massager $(\mathbf D,\mathbf V)$ of $\mathbf N^\T$.
To replace the last image by $\imf(\mathbf B_1\mathbf D^{-1})$ we need
$\mathbf B_1=\cmod(\mathbf P\mathbf U^\T\mathbf V,\mathbf D)$.
The multiplier $\mathbf U$ may be large and is not among the outputs
of Lemma~\ref{lem:slice}. To compute only the residues we need, use
\[
 \mathbf Z=\mathbf N^\T\mathbf V\mathbf D^{-1}\in\Z^{m\times m},
 \qquad \mathbf U^\T\mathbf V=\mathbf S^{-1}\mathbf T^\T\mathbf Z\mathbf D.
\]
Integrality follows from the massager condition for $\mathbf N^\T$.
The second identity follows from $\mathbf N\mathbf T=\mathbf U\mathbf S$.
Form the numerator of $\mathbf Z$ by the exact product and divide by
columns. Since $\mx{\mathbf V\mathbf D^{-1}}<1$, row $i$ of $\mathbf Z$
has height at most that of column $i$ of $\mathbf N$ plus $O(\log(2m))$.
Thus $D_c(\mathbf Z^\T)=O(mu)$.
Compute $\mathbf Z^\T\mathbf T$ columnwise modulo $\mathbf S$.
If $z$ is the residue at position $(j,i)$, then $zD_{jj}/s_i$ is an
integer representing $(\mathbf U^\T\mathbf V)_{ij}$ modulo $D_{jj}$.
Indeed a change by $s_i$ changes the quotient by $D_{jj}$.
This conversion costs $\soft(m^2u)$ by summing both sets of lengths.
A column-modular product gives $\mathbf B_1$.

\emph{Left map.} The annihilator is now $\rel(\mathbf D,\mathbf B_1)$.
Apply \eqref{eq:relations} with these inputs. Its call on the new
$\mathbf N$ is the second massager call. The final pair in
\eqref{eq:relations} represents the desired image by duality and
surjectivity. The length bounds follow from \eqref{eq:slice} and
$|\det\mathbf N\det\mathbf T|=\det\mathbf S$ at each application.
\end{proof}

\subsection{Lifting through the scalar}
Multiplication by $\sigma$ can shorten or kill a cyclic factor of the
original image. A modular Smith computation tells us the missing
orders. To recover independent generators we will use the same
computation at twice the modulus bit precision.

\begin{lemma}[Lifting generators through a scalar]\label{lem:lift}
Let $\mathbf A$ be nonsingular of order $n$ and $\sigma>0$ an integer.
Given $\mathbf A$, $\sigma$ and a representation of
$\imf(\sigma\mathbf A^{-1})$ with $O(n)$ columns, one can compute
a massager of $\mathbf A$ in $\soft(n^{\omega+o(1)}v)$ bit operations for
$v\ge\max(\bit(\sigma),\htm(\mathbf A)+\log(2n))$.
\end{lemma}
\begin{proof}
Insert or remove leading unit orders to obtain $n$ columns. This is
possible because the scaled group is generated by $n$ elements.
For $\sigma=1$ we are done. Otherwise denote the orders and numerator
columns by $t_i,\mathbf f_i$. Compute an invertible modular Smith transformation
\[
       \mathbf U_\sigma\mathbf A\mathbf V_\sigma
          \equiv\diag(c_i)\pmod{\sigma^2}.
\]
If $a_i$ are the original orders, $c_i=\gcd(a_i,\sigma^2)$.
Multiplication by $\sigma$ on the individual cyclic groups preserves
divisibility order and gives
\[
 \gamma_i=\gcd(c_i,\sigma)=\gcd(a_i,\sigma),\qquad
 t_i=a_i/\gamma_i,\qquad a_i=\gamma_i t_i .
\]
Let $h_i=\gcd(\sigma,t_i^{\bit(\sigma)})$, computed by modular powering.
This is the part of $\sigma$ supported on primes dividing $t_i$.
Indeed, if $p\mid t_i$ then
$\nu_p(a_i)>\nu_p(\sigma)$, so $\gamma_i$ contains the full $p$-part of
$\sigma$. Hence $h_i\mid \gamma_i$ and $\gcd(h_i t_i,\gamma_i/h_i)=1$.
This computation uses no factorization of $\sigma$.

Use the modular transformation to solve simultaneously
\[
           \mathbf A\mathbf x_i\equiv-\mathbf A\mathbf f_i/t_i
                   \pmod{\sigma}.
\]
Indeed $\mathbf f_i/t_i\equiv\sigma\mathbf y_i\pmod1$ with
$\mathbf A\mathbf y_i$ integral. Thus the right side is integral and
$\mathbf x_i=\sigma\mathbf y_i-\mathbf f_i/t_i$ is one possible lift.
By Chinese remaindering take the column $\mathbf w_i$ reduced modulo $a_i$
with
\begin{equation}\label{eq:crt}
 \mathbf w_i\equiv\mathbf f_i+t_i\mathbf x_i\pmod{h_it_i},\qquad
 \mathbf w_i\equiv\mathbf V_\sigma\mathbf e_i\pmod{\gamma_i/h_i}.
\end{equation}
In the first congruence, $\mathbf A(\mathbf f_i+t_i\mathbf x_i)$ is
divisible by $\sigma t_i$. In the second,
$\mathbf A\mathbf V_\sigma\mathbf e_i$ is divisible by $\gamma_i$ because
$\gamma_i\mid c_i$ and $\mathbf U_\sigma$ is invertible modulo $\sigma^2$.
Thus $\mathbf A\mathbf w_i\equiv0\pmod{a_i}$.

To check \eqref{eq:onto} fix a prime $p$ and put
$e=\nu_p(\sigma)$, $\alpha_i=\nu_p(a_i)$.
For $\alpha_i>e$ we have $p\mid t_i$. Hence the corresponding
$\mathbf w_i$ reduce to the independent columns $\mathbf f_i$ modulo
$p$ by \eqref{eq:crt} and the criterion following \eqref{eq:onto}. This suffices if $e=0$. Otherwise for each such $i$,
\[
 c_j(\mathbf V_\sigma^{-1}\mathbf w_i)_j
     \equiv0\pmod{p^{\min(2e,\alpha_i)}}.
\]
Here we used $\mathbf A\mathbf w_i\equiv0\pmod{a_i}$ and
the modular Smith decomposition. The exponent on the right exceeds
$e$, so all coordinates with $\alpha_j\le e$ vanish modulo $p$. In particular, when $\alpha_j=e$, working only modulo
$p^e$ would give no information about coordinate $j$. The columns with
$0<\alpha_i\le e$ are the corresponding unit vectors in these coordinates
by \eqref{eq:crt}. This proves independence of the union.

Finally $\sum_i\bit(a_i)=O(nv)$ by Hadamard and $t_i\mid a_i$.
The exact product and column divisions give the right-hand sides
with $O(v)$-bit entries, since $\mx{\mathbf f_i/t_i}<1$ and
$\mx{\mathbf A\mathbf f_i/t_i}\le n\mx{\mathbf A}$.
Reduce the same modular Smith multipliers modulo $\sigma$ to solve
all right-hand sides together. The scalar operations, including the
Chinese remaindering in \eqref{eq:crt}, cost $\soft(n^2v)$ in total.
The modular Smith computation and the products meet the stated bound.
\end{proof}

\paragraph{Why the square of the modulus appears.}
Take $\mathbf A=\diag(2,4)$ and $\sigma=2$. The scaled group has
a single nonzero element $\mathbf e_2/2$. A lift for the order-four
factor must therefore have numerator $\mathbf e_2\bmod 2$.
Modulo two the matrix is zero, so a valid modular right multiplier
can interchange the two coordinates. Its first column would supply
the same numerator $\mathbf e_2\bmod 2$ for the order-two factor.
Both columns meet their divisibility conditions, yet they fail
\eqref{eq:onto}. Modulo four, the diagonal $(2,0)$ distinguishes
the two positions.

\section{Arbitrary rank and linear systems}\label{sec:apps}

Any nonsingular minor of maximum order suffices for computing the
Smith entries. To compute the Hermite form we also need to know
where the pivot columns occur in the original order. We obtain both
sets of indices using Theorem~\ref{thm:main} and the rank identity
\eqref{eq:rank}.

\subsection{Finding a basis and the column rank profile}\label{sec:rank}
A prime preserving rank gives some independent rows and columns. It
can change the first independent columns, as $[\,3\ \ 1\,]$ modulo three
illustrates. We handle the two tasks separately.

\begin{lemma}[A rank-preserving prime]\label{lem:rank}
For any input $\mathbf A$ one can deterministically find an odd prime $p$
with $\rk_{\mathbb F_p}\mathbf A=\rk_{\Q}\mathbf A$ and a nonsingular
minor of this order in $\soft(n^{\omega+o(1)}H)$ bit operations.
\end{lemma}
\begin{proof}
Use the parameters of Section~\ref{sec:recursion} and \eqref{eq:block}
with $\rk\mathbf A-k\le\ell$. Handle bounded dimensions by testing
the minors directly and choosing an odd prime avoiding a nonzero
minor of maximum order, with empty determinant $1$.
Compute a massager of $\mathbf W$ by Theorem~\ref{thm:main} and
form \eqref{eq:small}. By \eqref{eq:rank} the resulting $\mathbf M$
has rank at most $r_*=a+\ell=O(n/b)$ even if both dimensions are large. It remains to compute its rank
exactly, since the numerical choice of $k$ may have missed nonzero
singular values.

Scan the columns of $\mathbf M$ in batches of at most $r_*$, retaining
a basis of the columns seen so far. Each update selects a column basis
of a matrix $\mathbf Z$ of width at most $2r_*$. Recurse on
$\mathbf Z^\T\mathbf Z$ for a rank-preserving prime, then select
independent Gram columns modulo this prime. Their nonzero modular minor certifies
independence over $\Q$. These indices give a basis for $\mathbf Z$ too,
because
\[
 \mathbf x^\T\mathbf Z^\T\mathbf Z\mathbf x=\norm{\mathbf Z\mathbf x}^2
 \quad\Longrightarrow\quad
 \ker_\Q(\mathbf Z^\T\mathbf Z)=\ker_\Q\mathbf Z .
\]
We use this kernel identity only over $\Q$. Repeat the scan on the
transpose for the rows. The selected rows and columns meet in a
nonsingular minor $\mathbf M_*$ by rank factorization.

Choose an odd prime avoiding
$\sigma|\det\mathbf W\det\mathbf J\det\mathbf M_*|$.
All factors are available from the construction and one application of
Theorem~\ref{thm:main} to $\mathbf M_*$, using empty determinant one.
The product has $O(nh)$ bits by Hadamard's bound and the order
bound on $\mathbf M_*$. Section~\ref{sec:modular} therefore gives a
prime of $O(\log(2nh))$ bits.
The nonzero minor $\mathbf M_*$ survives, and reduction cannot
increase rational rank. Hence this prime preserves the rank of $\mathbf M$. Since $\mathbf J,\mathbf W$ and
$\sigma$ remain invertible, \eqref{eq:rank} holds over the residue
field as well. Field elimination on $\mathbf A$ gives the desired minor.

There are $O(b)$ batches in the two scans. Each Gram matrix has
order $O(n/b)$ and height $O(t+\log(2n))=O(bh)$. For any fixed
$\varepsilon>0$, the Gram calls together use an
$O(b^{2-\omega-\varepsilon})=o(1)$ fraction of the parent weight
from Section~\ref{sec:complexity}. All products, field eliminations
and applications of Theorem~\ref{thm:main} at the node together cost
$\soft(n^{\omega+\varepsilon}H)$. This closes the induction.
\end{proof}

\begin{lemma}[Ordered columns]\label{lem:profile}
The column rank profile of an integer matrix of any rank can be
computed deterministically in $\soft(n^{\omega+o(1)}H)$ bit operations.
\end{lemma}
\begin{proof}
Compute the profile directly for bounded dimensions. Otherwise take
$\ell$ from \eqref{eq:parameters}. Process consecutive blocks of width $\ell$,
allowing a shorter final block. For each block select the pivot in \eqref{eq:block}
using only the columns preceding it. Extend the column shear by the identity
and apply the row shear to the new columns too. Form \eqref{eq:small}
for the concatenation. The row shear acts on every prefix, and the column shear mixes
only columns that precede the new block. The pivot and its digit
matrices stay fixed when we truncate after any $j$ new columns. If
$\mathbf A_j,\mathbf M_j$ denote the corresponding original and compressed
prefixes, then $\rk\mathbf A_j=k-a+\rk\mathbf M_j$ for every $j$, including
zero. Subtracting the identity at $j=0$ shows that the new pivot
positions are exactly the rank increases of the compressed prefixes.
For an empty initial prefix take $k=a=0$.

Use Lemma~\ref{lem:rank} to keep just a column basis of $\mathbf M_0$.
Append the new compressed columns to obtain a matrix $\mathbf Z$ of
width $O(\ell)$. Recurse on the profile of $\mathbf Z^\T\mathbf Z$
and read the indices belonging to the new block. Replacing the old columns by a basis preserves their span in every
new prefix. Equality of the rational kernels of $\mathbf Z$ and
$\mathbf Z^\T\mathbf Z$ preserves all prefix relations, by padding a
relation with zeros. This profile recursion has the
same size and height bounds as the rank recursion, with the unordered
basis computations counted as nonrecursive work.
\end{proof}

\subsection{Hermite bases of relations}\label{sec:relations}
The deterministic ingredients are now available for the relation
algorithm of Labahn and Storjohann \cite[Figure~1 and
Sections~8--9]{LS}. Lemma~\ref{lem:rank} replaces the choice of a row
basis, and Theorem~\ref{thm:main} replaces every call for a massager,
including the calls on matrices of unequal column lengths. We give
the reduction to make explicit which costs depend on the maximum
entry height.

\begin{lemma}[Hermite basis of a relation lattice]\label{lem:relations}
Let $\mathbf N$ have full column rank and let $\mathbf E$ be an integer
matrix of the same width, with all dimensions at most $n$. If both
matrices have height at most $H$, the Hermite basis of
$\rel(\mathbf N,\mathbf E)$ can be computed deterministically in
$\soft(n^{\omega+o(1)}H)$ bit operations. When $\mathbf N$ is square, it
suffices to assume $D_c(\mathbf N)+D_c(\mathbf E)=O(nH)$.
\end{lemma}
\begin{proof}
Let $n_0$ be the number of rows of $\mathbf E$. An empty modulus
gives the identity basis, and for $n_0=0$ the answer is empty.

\smallskip\noindent
\emph{Reduction to a surjective map.}
Choose a nonsingular row submatrix $\mathbf N_1$ of $\mathbf N$
using Lemma~\ref{lem:rank} if necessary. Write $\mathbf N_2$ for the
remaining rows and let $(\mathbf D,\mathbf V)$ be a massager of
$\mathbf N_1$. Put
\[
 \mathbf B=\cmod(\mathbf N_2\mathbf V,\mathbf D),\qquad
 \mathbf E'=\cmod(\mathbf E\mathbf V,\mathbf D).
\]
The map $\mathbf z^\T\mapsto \mathbf z^\T\mathbf V\bmod\row(\mathbf D)$
has kernel $\row(\mathbf N_1)$. Thus
$\rel(\mathbf N,\mathbf E)=\rel(\mathbf T,\mathbf E')$, where
$\row(\mathbf T)=\row(\mathbf D)+\row(\mathbf B)$ by
Lemma~\ref{lem:slice}. When $\mathbf N_2$ is empty take $\mathbf T=\mathbf D$.
Apply \eqref{eq:rowmass} to $\mathbf T$ and then \eqref{eq:relations}
to the resulting diagonal modulus. This yields $\rel(\mathbf S,\mathbf F)$
satisfying \eqref{eq:onto}, as in \cite[Lemma~48]{LS}.
Consequently its Hermite basis $\mathbf H$ satisfies
\[
 \det\mathbf H=[\Z^{1\times n_0}:\rel(\mathbf S,\mathbf F)]
   =\det\mathbf S\mid |\det\mathbf N_1|.
\]
The divisibility follows also from the determinant identity after
\eqref{eq:slice}. By Hadamard's bound applied column by column,
$\log|\det\mathbf N_1|=O(n(H+\log(2n)))$ in either input model.
The products and the constant number of massager calls therefore fit
the claimed cost by Section~\ref{sec:products}. The only call requiring
a maximum entry height was the row selection for a nonsquare modulus.

\smallskip\noindent
\emph{Splitting the columns.}
At a recursive node only a known interval of $m$ columns of $\mathbf H$
may differ from the identity. Initially this interval is $[1,n_0]$.
In the quotient by its row lattice, every coordinate outside that
interval is a combination of the $m$ active coordinates, by the
corresponding row of $\mathbf H$. There are thus at most $m$ nonunit
invariant factors. Adjust leading units to give $\mathbf S$ order $m$.

Split the interval after the last index $j$ of the first half.
Let $\mathbf H_1$ and $\mathbf H_2$ agree with $\mathbf H$ on the first
and second halves, respectively, and have identity columns elsewhere.
Upper triangularity gives $\mathbf H=\mathbf H_2\mathbf H_1$.
The following two subproblems determine these columns in order.
\begin{enumerate}
\item The rows of $\mathbf H_1$ generate the sum of $\row(\mathbf H)$
and the coordinate rows after $j$. Indeed, adding those rows allows
one to clear every entry after $j$. The modulus for the first child is
therefore the sum of $\row(\mathbf S)$ and the span of the rows of
$\mathbf F$ after $j$. Compute its basis by Lemma~\ref{lem:slice},
pass to Smith coordinates by \eqref{eq:rowmass}, and recurse.
The new map remains onto because the target is a quotient.
\item Set $\mathbf B=\cmod(\mathbf H_1\mathbf F,\mathbf S)$. A row
$\mathbf x^\T$ satisfies $\mathbf x^\T\mathbf H_1\in\row(\mathbf H)$
exactly when $\mathbf x^\T\in\rel(\mathbf S,\mathbf B)$.
Since $\mathbf H_1$ is invertible over $\Q$, this last lattice is
$\row(\mathbf H_2)$. Apply \eqref{eq:relations} to make the map onto
and recurse. Concatenate the two sets of active columns.
\end{enumerate}
For $m=1$ let $i$ be the active coordinate and $d$ the single order.
If $d=1$ return the identity column. Otherwise the quotient is generated
by coordinate $i$, so $f_i$ in the single column $\mathbf f$ is a unit
modulo $d$. The pivot is $d$, the entries above it are
$-f_j f_i^{-1}\bmod d$ for $j<i$, and the entries below it vanish.

\smallskip\noindent
\emph{Cost of the recursion.}
At a node put $\delta=\log\det\mathbf S$ and
$u=\lceil\log(2n)\rceil+\lceil\delta/m\rceil$. Each of the two
massager inputs has order $m$ and total column length $O(mu)$.
In the update for $\mathbf B$ we use
$\mathbf H_1\mathbf F=\mathbf F+(\mathbf H_1-\I)\mathbf F$,
so only the active columns of $\mathbf H_1-\I$ and the corresponding
rows of $\mathbf F$ enter the product. The pivot bounds give
$O(m+\delta)$ total length for these columns. Batching tall products
in groups of $m$ rows bounds the work of the node by
\[
 \soft(n_0 m^{\omega-1+o(1)}u)
     =\soft\bigl(n_0 m^{\omega-2+o(1)}(m+\delta)\bigr).
\]
The bound includes the one-column case. The child log determinants
sum to $\delta$ because $\mathbf H=\mathbf H_2\mathbf H_1$.
At each level the active widths sum to at most $n_0$ and the log
determinants sum to at most $\log|\det\mathbf N_1|$. Since $m\le n$
and $\omega\ge2$, each level costs $\soft(n^{\omega+o(1)}H)$ bit
operations. There are $O(\log(2n))$ levels.
\end{proof}

\subsection{Recovering the outputs}\label{sec:outputs}
\begin{proof}[Proof of Theorem~\ref{thm:apps}]
Compute the rank and a rank-preserving prime by Lemma~\ref{lem:rank}
and the column rank profile by Lemma~\ref{lem:profile}.
At rank zero, both forms are zero and the empty index sets give
\eqref{eq:compact} with no nonzero rows. The system has a solution
precisely for a zero right-hand side, in which case we return zero.
Assume henceforth $r>0$. Permute rows and columns to put an invertible
minor of order $r$ first. Retain the block names of \eqref{eq:block}.
The lower right block now equals $\mathbf C\mathbf W^{-1}\mathbf B$.

\smallskip\noindent\emph{Smith form.}
Projection onto the first $r$ coordinates is injective on the rational
column space. It sends the column lattice and its saturation
(the integer points of that space) respectively to
\[
 \Lambda=[\,\mathbf W\ \mathbf B\,]\Z^c,\qquad
 \Gamma=\{\mathbf z\in\Z^r:\mathbf C\mathbf W^{-1}\mathbf z
                                  \text{ is integral}\},
\]
where $c$ is the input width. Indeed the column space is the graph of
$\mathbf C\mathbf W^{-1}$, which gives the integrality condition
defining $\Gamma$. Unimodular changes of coordinates preserve
the quotient of the saturation by the column lattice. For a Smith
diagonal this quotient is $\bigoplus_{i=1}^r\Z/s_i\Z$, so the invariant
factors of $\Gamma/\Lambda$, padded to $r$, are the positive Smith entries.

Compute row Hermite bases $\mathbf H_\Lambda,\mathbf H_\Gamma$ of the
transposed lattices. The first is the Hermite basis of
$[\,\mathbf W\ \mathbf B\,]^\T$, obtained from
Lemma~\ref{lem:relations} with coefficient matrix $\I_r$.
For the second use
$\Gamma^\T=\imf(\mathbf W^{-\T}\mathbf C^\T)^\perp$.
Corollary~\ref{cor:outer} applied to $\mathbf W$ gives the representation
$\mathbf G_W^\T\mathbf S_W^{-1}(\mathbf C\mathbf F_W)^\T$ modulo $1$.
Use Lemma~\ref{lem:restrict} with the parenthesized product reduced
by columns, then apply Lemma~\ref{lem:relations} to the resulting
annihilator. Both indices in $\Z^r$ divide $|\det\mathbf W|$, since
$\mathbf W\Z^r\subseteq\Lambda\subseteq\Gamma\subseteq\Z^r$.
In particular both Hermite bases have total column length
$O(r(H+\log(2n)))$.

A massager $(\mathbf S,\mathbf F)$ of $\mathbf H_\Lambda$ identifies
the required subgroup in Smith coordinates with the rows of
$\cmod(\mathbf H_\Gamma\mathbf F,\mathbf S)$ modulo $\mathbf S$.
By \eqref{eq:slice} this is $\row(\mathbf T)/\row(\mathbf S)$.
Right multiplication by $\mathbf T^{-1}$ identifies it with
$\Z^{1\times r}/\row(\mathbf N)$. Apply Theorem~\ref{thm:main} to
$\mathbf N$ using its column lengths, then restore the zero entries.

For a square input, return determinant zero if the rank is below
the order. In the nonsingular case put $\Delta=\prod_i s_i$. The odd
rank-preserving prime gives $\Delta\not\equiv0\pmod p$.
Compute $\det\mathbf A\bmod p$ to distinguish $\Delta$ from $-\Delta$.

\smallskip\noindent\emph{Hermite form.}
In the original column order choose a set $\mathcal J$ of $r$ independent
rows $\mathbf A_{\mathcal J}$. Let $\mathbf W_{\mathcal P}=\mathbf A_{\mathcal J,\mathcal P}$
and compute $\mathbf H_{\mathcal P}$ from $\mathbf A_{:,\mathcal P}$
by Lemma~\ref{lem:relations} with coefficient matrix $\I_r$.
Restriction to the profile columns is injective on the rational row
space. Its inverse sends a row $\mathbf z^\T$ to
$\mathbf z^\T\mathbf W_{\mathcal P}^{-1}\mathbf A_{\mathcal J}$.
Every row of $\mathbf H_{\mathcal P}$ has an integral extension in
the input row lattice, so uniqueness makes \eqref{eq:compact}
integral. The same argument shows that its rows generate the lattice.
Each nonpivot column depends only on earlier pivot columns, giving
the required leading positions. Restore zero rows at the bottom.
For full column rank, $\mathbf H_{\mathcal P}$ already contains all
the nonzero rows.

For the output bound take $\mathbf U$ unit upper bidiagonal of order $m$
with superdiagonal $-2^{H-1}$, $H\ge2$. In the order-$2m$ matrix
$\left[\begin{smallmatrix}\mathbf U&\mathbf e_m\mathbf 1^\T\\0&0\end{smallmatrix}\right]$
the last $m$ columns of the Hermite basis become copies of
$\mathbf U^{-1}\mathbf e_m=(2^{(m-i)(H-1)})_{i=1}^m$,
requiring $\Omega(m^3H)$ bits.

\smallskip\noindent\emph{One right-hand side.}
Test rational consistency by comparing the ranks before and after
adjoining the right-hand side. If they agree, the first $r$ equations
in the permuted system imply all the others. Let $\mathbf y$ be the
corresponding $r$ entries of the right-hand side. Setting free variables
to zero gives a rational solution by a nonsingular solve
\cite[Theorem~22]{BLS19}, but may give a larger denominator than needed.
For example, $6x_1+10x_2=1$ has a solution $(1,-1/2)$, whereas setting
$x_2=0$ gives denominator six.

Use the first-coordinate construction of \cite[Section~10.5]{LS}
with a general row modulus. Compute the Hermite basis of
\[
       \rel\left(\mathbf W^\T,
                   \binom{\mathbf y^\T}{\mathbf B^\T}\right)
\]
by Lemma~\ref{lem:relations}. A row $(a,\mathbf v^\T)$ belongs to
this lattice precisely when $a\mathbf y+\mathbf B\mathbf v\in
\mathbf W\Z^r$. Thus the possible first coordinates are exactly
the integers $a$ for which the system with right-hand side
$a\mathbf y$ has an integer solution. They form the ideal generated
by the first pivot $a_0>0$. If $(a_0,\mathbf v^\T)$ is the first row,
a rational solution in block coordinates is
\begin{equation}\label{eq:mind}
 \frac{1}{a_0}
 \begin{bmatrix}
   \mathbf W^{-1}(a_0\mathbf y+\mathbf B\mathbf v)\\ -\mathbf v
 \end{bmatrix}.
\end{equation}
The numerator is integral. Any common denominator of any solution is
a positive member of the ideal, so $a_0$ is minimal. In particular,
an integer solution exists exactly when $a_0=1$.
The determinant of the basis divides $|\det\mathbf W|$ by the index
formula in the proof of Lemma~\ref{lem:relations}. Hence the total
bit length of its first row is $O(n(H+\log(2n)))$.

\smallskip\noindent\emph{Precision and output cost.}
Take $\Delta_W=|\det\mathbf W|$ from the Smith
form and set $u=H+\lceil\log(2n)\rceil$. In \eqref{eq:mind}
the height of $\mathbf z=a_0\mathbf y+\mathbf B\mathbf v$ is
$O(nu)$. In each Cramer numerator only \emph{one} column has this height.
The remaining $r-1$ columns have height at most $H$, so the numerators
have $O(nu)$ bits. Choose a prime avoiding $\Delta_W$ and a power of
it larger than twice the Cramer bound. Use Lemma~\ref{lem:queries}
with one column, precision $O(nu)$ and dimension padded to $n$ if
necessary. Multiplying by $\Delta_W$ before centering recovers the
integer numerator $\Delta_W\mathbf W^{-1}\mathbf z$ exactly.
Undo the column permutation to return a solution of the original system.

It remains to justify the product $\mathbf B\mathbf v$ and the
expansion of a requested column in \eqref{eq:compact}.
Both reduce to multiplying a matrix of total column length $O(nu)$
by a vector with $O(nu)$ bits \emph{per entry}. For the latter task
first solve with $\mathbf W_{\mathcal P}$ and clear its determinant
denominator, then multiply by $\mathbf H_{\mathcal P}$ and divide exactly.
Apply the shifted digit product of \cite[Lemma~52]{BLS23}, padding
with zeros as needed. Expand the matrix into $O(n)$ digit columns
of width $u$. Opposite digit $i$ of column $j$ place a row containing
the base-$2^u$ digits of vector entry $j$ shifted by $i$ positions.
The resulting right operand has $O(n)$ columns. One ordinary short
matrix product and a carry pass compute the answer within the bound.
\end{proof}

\clearpage

\appendix
\section{Choosing an integer pivot block}\label{sec:pivot}

Nonsingularity alone gives a poor bound on the precision needed
in \eqref{eq:key}. A unit upper bidiagonal block of order $k$ with
superdiagonal $-2^{H-1}$ has an inverse entry of magnitude
$2^{(k-1)(H-1)}$. We construct two shears of logarithmic height
so that we can pay for the inverse bound by reducing the order
of the pivot.

\begin{proposition}\label{prop:pivot}
Let $\mathbf A$ have $a$ rows and $c$ columns, $a,c\le n$, and let
$h\ge\htm(\mathbf A)+\lceil\log(2n)\rceil$.
For $1\le\ell\le n$ set $w=\lceil4nh/\ell\rceil$.
In $\soft(n^{\omega+o(1)}w)$ bit operations one can deterministically find
$k$ and integral shears
\[
 \mathbf X=\begin{bmatrix}\I_k&0\\\mathbf T_x&\I_{c-k}\end{bmatrix},
 \qquad
 \mathbf Y=\begin{bmatrix}\I_k&\mathbf T_y^\T\\0&\I_{a-k}\end{bmatrix}
\]
with $O(\log(2n))$-bit entries such that $0\le\rk\mathbf A-k\le\ell$.
The leading order-$k$ block $\mathbf W$ of $\mathbf Y\mathbf A\mathbf X$
satisfies $\norm{\mathbf W^{-1}}\le2^w(2n)^{32}$ for $k>0$.
For nonsingular input of order $n$ one may prescribe $k=n-\ell$.
\end{proposition}

\paragraph{Choice of subspaces.}
We first select right singular directions on which $\mathbf A$ has
gain at least $2^{-w-1}$. Integrality limits the number of nonzero
directions that the selection may miss. We then approximate each
selected subspace by a graph of an integer matrix, in the sense
that projection from the graph onto that subspace has a controlled
least singular value. A second graph, for the resulting column
space, gives the row shear. We call an orthonormal column basis a
\emph{frame}. All real computations below use dyadic approximations.
They serve only to choose the integer shears.

\subsection{Positive definite inversion}\label{sec:spd}
We use the recursive Schur complement inversion of
Demmel, Dumitriu and Holtz \cite[Section~3.2]{DDH}.
The following fixed-point error estimate suffices for our precision
range.

\begin{lemma}\label{lem:spd}
For symmetric dyadic input of order at most $n$ with spectrum
in $[2^{-L},2^L]$, $L,P\ge1$, inversion to operator error $2^{-P}$ costs
$\soft(n^{\omega+o(1)}(L+P))$ bit operations provided the integer and fractional
parts of the input have $O(L+P+\log(2n))$ bits.
\end{lemma}
\begin{proof}
Recursively invert the leading half and its Schur complement. Use exact
block products, rounding symmetrically at each Schur complement and
assembled inverse. At leaves round reciprocals.

With $f$ fractional bits, each rounding has norm error at most $n2^{-f}$.
An inverse rounding $\mathbf B^{-1}\mapsto\mathbf B^{-1}+\boldsymbol\Delta$
amounts to replacing $\mathbf B$ by
$(\I+\mathbf B\boldsymbol\Delta)^{-1}\mathbf B$.
The change has norm at most
$2\norm{\mathbf B}^2\norm{\boldsymbol\Delta}$ when
$\norm{\mathbf B}\norm{\boldsymbol\Delta}\le1/2$.
Thus the first inverse perturbs the leading block before elimination.
With that block fixed, a perturbation of the Schur complement adds
unchanged to the trailing diagonal block. Applying these two
observations up the recursion, every local error can be realized by a
change in a diagonal block of the original input. This argument uses
the same rounded leading inverse in the Schur complement and in the
assembled inverse.

Until the total perturbation reaches $2^{-L-1}$, every block and inverse
has norm at most $2^{L+1}$. Indeed principal submatrices preserve the
spectral interval, and a Schur complement has inverse a principal submatrix
of the inverse. There are fewer than $4n$ roundings, each contributing
at most $2^{2L+3}n2^{-f}$. Taking $f=P+6L+4\lceil\log(2n)\rceil+12$
keeps their sum below the threshold and gives forward error at most
$2^{-P}$ by the inverse difference identity. This also closes the
perturbation argument by induction over the roundings. Between two
roundings we take a constant number of exact sums and products of
numbers with $O(f+L)$ bits, including the common dyadic scale.
Two half-size calls and a constant number of products per node give
the claimed cost.
\end{proof}

\subsection{Spectral cuts and frames}\label{sec:frames}
The cubic $z\mapsto3z^2-2z^3$ becomes the Newton--Schulz sign
iteration $x\mapsto x(3-x^2)/2$ after $x=2z-1$.
See \cite[Eq.~(6) and Algorithm~1]{Shah} for a finite-precision
analysis of the sign iteration. We use its trace to find a gap
deterministically. The rank of a projector and a frame of its range
will always refer to the exact projector at the chosen cut.

\begin{lemma}[A gap and a projector]\label{lem:cut}
Let $\mathbf B$ be real symmetric of order at most $n$, with spectrum
in $[0,1]$. For $P\ge1$, one can choose a dyadic
$\theta\in[1/3,2/3]$ at distance $\Omega(1/n)$ from the spectrum,
find the exact number of eigenvalues above $\theta$, and approximate
the projector onto their eigenspaces to operator error $2^{-P}$.
It suffices to know $\mathbf B$ to operator error $2^{-f}$ and use
$f=P+O(\log(2n)+\log(P+2))$ fractional bits. The computation uses
$O(\log^2(2n)+\log(P+2))$ matrix products and entrywise operations of
the same order per entry.
\end{lemma}
\begin{proof}

Start with $[3/8,5/8]$, put $N=2n$, $j_*=\lceil\log N\rceil+3$,
$\epsilon=2^{-j_*-6}$, and approximate the increasing step on $[-1,1]$ by
starting at $1/2+x/4$ and iterating $z\mapsto3z^2-2z^3$.
For $|z-1/2|\le1/4$ the distance to $1/2$ grows by a factor at least
$11/8$. For $z\le1/4$ the next iterate is at most $3z^2$, and similarly
near one. Thus $O(\log N)$ iterations give a polynomial $g$ of error
at most $N^{-12}$ for $|x|\ge\epsilon$.

For $\theta\in[3/8,5/8]$ the function
$T(\theta)=\tr g(\mathbf B-\theta\I)$ is nonincreasing, with total
decrease at most $n$. Bisect $j_*$ times, estimating each trace within $1/128$.
Keep the half with smaller estimated decrease of $T$, breaking ties
to the left. Each of the two estimated decreases differs from the true
one by at most $2/128$. Thus the true decrease on the retained half
is at most half the previous decrease
plus $4/128$. The final decrease is at most
$n2^{-j_*}+8/128<1/2$. The final interval has length $16\epsilon$.
An eigenvalue within $\epsilon$ of its midpoint would therefore
contribute at least $1-2N^{-12}$ to the decrease. The midpoint gives
the desired cut.

For the final projector run the iteration to scalar error at most
$\min(2^{-P-2},1/(16n))$ outside the gap. This takes
$O(\log N+\log(P+2))$ steps by quadratic convergence. On the operator
norm ball of radius two the cubic is Lipschitz with an absolute
constant, by telescoping differences of products. Each rounded
matrix product introduces operator error at most $n2^{-f}$.
After $s$ steps the error relative to the exact iterate is at most
$C^{s+1}n2^{-f}$ for an absolute $C$. Choose the constant in $f$
large enough that this is at most $\min(2^{-P-2},1/(256n))$.
This keeps all iterates in the ball, since the exact ones have norm
at most one. It also bounds each trace error by $1/128$ and the
error of the final trace from the exact rank by less than $1/4$.
Round the latter trace to the nearest integer. Recomputing every
trace from the same input makes the error bound valid for any
sequence of bisection decisions.
\end{proof}

\begin{lemma}[A frame from a projector]\label{lem:frame}
Let $\boldsymbol\Pi$ be an orthogonal projector of order at most $n$.
For any fixed $C>0$, one can deterministically approximate a frame
of its range to operator error $(2n)^{-C}$ in $n^{\omega+o(1)}$ bit
operations. Input precision $O_C(\log^2(2n))$ bits suffices.
\end{lemma}
\begin{proof}
Split a projector $\boldsymbol\Pi$ into two coordinate halves. Use
Lemma~\ref{lem:cut} to choose a cut $\theta$ for $\boldsymbol\Pi_{11}$ and use $1-\theta$ for
$\boldsymbol\Pi_{22}$. To see why, write
$\boldsymbol\Pi=\mathbf U\mathbf U^\T$ for any exact frame and split
its rows into $\mathbf U_1,\mathbf U_2$. The matrices
$\mathbf U_i^\T\mathbf U_i$ sum to $\I$ and have the same nonzero spectra
as the respective diagonal blocks of $\boldsymbol\Pi$. In a common
eigenbasis their paired eigenvalues are $\lambda$ and $1-\lambda$.
Thus the complementary cut has the same gap, apart from possible
zero or unit eigenvalues which are at least $1/3$ from the cut.
The selected spaces therefore map
under $\mathbf U_i^\T$ onto orthogonal complementary spaces with singular
values at least $1/\sqrt3$. Recursively compute their frames
$\mathbf B_1,\mathbf B_2$. Then
$\mathbf Z=\boldsymbol\Pi\diag(\mathbf B_1,\mathbf B_2)$ spans the desired
range with singular values in $[1/\sqrt3,1]$. The iteration
$\mathbf Z\gets\mathbf Z(3\I-\mathbf Z^\T\mathbf Z)/2$ normalizes them
quadratically since $1-x(3-x^2)/2=(1-x)^2(x+2)/2$.
Scalar and empty cases are immediate.

For precision, compare to the exact recursion using the same chosen
cuts, interpreting normalization as the limit of the iteration.
The exact normalized frame is determined by the two child frames.
On the norm ball of radius two the rectangular normalization map
has an absolute Lipschitz bound, as in Lemma~\ref{lem:cut}.
To obtain $P$ output bits, its $O(\log(P+2))$ steps require the
projector and the two child frames to
$P+O(\log(2n)+\log(P+2))$ bits. The error of a block diagonal pair
is the maximum of the two errors. The children in turn require
their input projectors to higher accuracy. Applying
Lemma~\ref{lem:cut} to produce these inputs adds
$O(\log(2n)+\log(P'+2))$ guard bits for a request of $P'$ bits.
There are $O(\log(2n))$ levels. Starting with $P=O_C(\log(2n))$,
the total budget is $O_C(\log^2(2n))$ bits, since throughout this
range the guard cost per level is $O_C(\log(2n))$. Rounding traces
determines all dimensions exactly. Two half-size calls and a
polylogarithmic number of products per node give the cost bound.
\end{proof}

\subsection{Integer shears}\label{sec:graph}
The graph below must be transverse to the orthogonal complement of
the selected subspace, even when neither coordinate block of a frame
is well conditioned.

\begin{lemma}[Rounding a shear]\label{lem:graph}
Given a rank-$k$ orthogonal projector on $\R^c$, $c\le n$,
to $O(\log^2(2n))$ bits of precision with a sufficiently large
constant, one can compute an integral $(c-k)\times k$ matrix
$\mathbf T$ of height $O(\log(2n))$ in $n^{\omega+o(1)}$ bit operations
such that, for any frame $\mathbf U$ of the projector's range and $k>0$,
\begin{equation}\label{eq:graph}
 \sigma_{\min}\left(\mathbf U^\T\binom{\I_k}{\mathbf T}\right)
             \ge [16(2n)^9]^{-1}.
\end{equation}
\end{lemma}
\begin{proof}
For $0<k<c$ use Lemma~\ref{lem:frame} to compute a frame $\binom{\mathbf B_1}{\mathbf B_2}$ of the
orthogonal complement with $\mathbf B_2$ square. Put
$\mathbf D_*=\mathbf B_2^\T\mathbf B_2$ and let $\boldsymbol\Pi$
project below a cut of $\mathbf D_*$ obtained by
Lemma~\ref{lem:cut}. We describe the construction at the exact
projectors associated with the computed cuts.
The corresponding low space of $\mathbf B_2\mathbf B_2^\T$ has the
same dimension. Multiply its frame by the transpose of the first low
frame to obtain a partial isometry $\mathbf V_*$ between them. Set
\[
 \mu=(2n)^8,\qquad \mathbf R_*=\mathbf B_2(\I-\boldsymbol\Pi)+\mathbf V_*,
 \qquad \mathbf T_*=-\mu\mathbf R_*\mathbf B_1^\T .
\]
The two summands of $\mathbf R_*$ act on orthogonal spaces and have
orthogonal images, so $\norm{\mathbf R_*}\le1$. For the low-space
frames choose accuracy $(2n)^{-16}$. We can approximate $\mathbf T_*$
within $1/4$ entrywise, since only a constant number of products of
norm-bounded matrices and a factor $\mu$ intervene. To supply the inputs
to these frame computations, obtain the preceding complement frame
to $O(\log^2(2n))$ bits. The precision estimate in
Lemma~\ref{lem:frame} remains $O(\log^2(2n))$ for a request of
$O(\log^2(2n))$ output bits. There are only constantly many such
successive calls. Round the resulting approximation to integers.
The error from $\mathbf T_*$ is at most $3/4$ per entry and hence
$\norm{\mathbf T-\mathbf T_*}\le2n$.

To verify rounding, use $\mathbf B_1^\T\mathbf B_1=\I-\mathbf D_*$.
The unrounded Schur complement
$\mathbf B_2-\mathbf T_*\mathbf B_1=\mathbf B_2+\mu\mathbf R_*(\I-\mathbf D_*)$
maps high and low eigenspaces to orthogonal spaces. On the high space
its singular values are $\sqrt{\lambda}(1+\mu(1-\lambda))$.
On the low space its gain is at least $\mu/3-1$ by the triangle inequality.
Hence for unit $\mathbf x$ and $y=\norm{\mathbf B_1\mathbf x}$,
\[
 \norm{(\mathbf B_2-\mathbf T_*\mathbf B_1)\mathbf x}
 \ge\max\big\{1/2,(\mu/4)\norm{(\I-\mathbf D_*)\mathbf x}\big\}
 \ge\max\{1/2,\mu y^2/4\}.
\]
The rounding loss is at most $2ny$. Split at $y=1/(8n)$ to see that
at least $1/4$ remains in both ranges. In fact for $y\le1/(8n)$ the loss is at most $1/4$, and otherwise
$\mu y/4\ge4n$. Put $\mathbf D_\circ=\mathbf B_2-\mathbf T\mathbf B_1$,
so $\norm{(\mathbf D_\circ)^{-1}}\le4$. The identity
\[
 \begin{bmatrix}\I&\mathbf B_1\\\mathbf T&\mathbf B_2\end{bmatrix}^{-1}
 =
 \begin{bmatrix}\I&0\\0&0\end{bmatrix}
 +\binom{-\mathbf B_1}{\I}(\mathbf D_\circ)^{-1}
    \begin{pmatrix}-\mathbf T&\I\end{pmatrix}
\]
bounds the inverse norm by $16(2n)^9$, since
$\norm{\mathbf T}\le\mu+2n$. Expressing the columns of the original
block matrix in the orthogonal basis formed by $\mathbf U$ and the
complement frame makes it block lower triangular. Its first diagonal
block is $\mathbf U^\T\binom{\I_k}{\mathbf T}$, so the inverse of that
block obeys the same bound. This proves \eqref{eq:graph}. For $k=c$
take the identity graph, and for $k=0$ no columns are needed.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:pivot}]
Set $\eta=2^{-w}$. Use Lemmas~\ref{lem:spd}
and~\ref{lem:cut} to make a spectral cut on
$\I-\eta^2(\mathbf A^\T\mathbf A+\eta^2\I)^{-1}$.
The positive definite input has spectrum in $[2^{-2w},2^{2h}+1]$.
A singular value $x$ gives filter eigenvalue $x^2/(x^2+\eta^2)$, so
retained singular values exceed $\eta/2$ and omitted ones are below
$2\eta$. By Cauchy--Binet, the squared product of the positive singular
values is the sum of the squares of all maximal-rank minors.
It is at least one for an integer matrix, using the empty product
for rank zero.
If $j$ positive singular values are omitted, $1\le2^{nh}(2\eta)^j$,
hence $j\le nh/(w-1)\le\ell$.

Use Lemma~\ref{lem:frame} to obtain a frame of the retained space.
In the prescribed case keep its first $n-\ell$ columns. The product
of the chosen frame and its transpose gives the required projector
to the input precision of Lemma~\ref{lem:graph}. Let $k$ be its width. For $k=0$ return the
identity shears. Apply \eqref{eq:graph} to this frame to form the
first $k$ columns $\mathbf X_0$ of $\mathbf X$. Projection onto the whole
retained space dominates projection onto the chosen subspace, so
$\sigma_{\min}(\mathbf Z)\ge\eta/(32(2n)^9)$ for $\mathbf Z=\mathbf A\mathbf X_0$.
Apply \eqref{eq:graph} to $\mathbf Z(\mathbf Z^\T\mathbf Z)^{-1}\mathbf Z^\T$
to obtain $\mathbf T_y$. Since $\norm{\mathbf Z}\le 2^h(2n)^{O(1)}$, the Gram inverse uses
$L=O(w+\log(2n))$ in Lemma~\ref{lem:spd}, with
$O(h+\log(2n))$ guard bits for the two products. For a frame
$\mathbf U_Z$ of this column space, write
$\mathbf Z=\mathbf U_Z(\mathbf U_Z^\T\mathbf Z)$. The second factor
has the same singular values as $\mathbf Z$. By \eqref{eq:graph}
the first $k$ rows of $\mathbf Y$ applied to $\mathbf U_Z$ have
least singular value at least $1/(16(2n)^9)$. Thus
\[
 \norm{\mathbf W^{-1}}\le 512(2n)^{18}2^w\le (2n)^{32}2^w.
\]
The two positive definite inversions take $\soft(n^{\omega+o(1)}w)$ bit
operations. The frame computations and rounding fit the same bound.
\end{proof}

\section{A construction using one modulus at a time}\label{sec:alternative}

This appendix gives an alternative proof of Lemma~\ref{lem:slice}
by a variant of the slicing algorithm of \cite[Sections~5--7]{LS}.
It shows why the three identities suffice even if the returned bases
are not in Hermite form. For a single modulus we use
\cite[Lemma~9 and Theorem~10]{LS}, based on the modular Howell
algorithm of Storjohann and Mulders \cite[Section~4]{SM98}.
If the row lattice of a width-$r$ input contains $q\Z^{1\times r}$
and its entries have $O(\log(2q))$ bits, its Hermite basis can be
computed in $\soft((n_0+r)r^{\omega-1+o(1)}\log(2q))$ bit operations for
$n_0$ rows. The case $q=1$ is immediate.

\paragraph{One group of columns.}

Group the orders by bit lengths in $[1,u],(u,2u],\ldots$, now in increasing
order. Split $\mathbf S=\diag(\mathbf S_1,\mathbf S_2)$ and
$\mathbf B=[\,\mathbf B_1\ \mathbf B_2\,]$ after the first nonempty group
of width $r$, largest order $q$ and bit bound $v$.
Every order in $\mathbf S_1$ divides $q$.
Compute the Hermite basis $\mathbf T_1$ of the rows of
$\mathbf B_1,\mathbf S_1$. Solve
\[
 \mathbf T_1\equiv\mathbf E_1\mathbf B_1,\qquad
 \mathbf B_1+\mathbf C_1\mathbf T_1\equiv0\pmod{\row(\mathbf S_1)} .
\]
Both congruences are rowwise modulo $\row(\mathbf S_1)$.
Include the rows of $\mathbf S_1$ among the generators and solve modulo $q$,
since $\row(\mathbf S_1)$ contains $q\Z^{1\times r}$. Use the tree in
Section~\ref{sec:modular} for the first solve and batches of $r$ targets
for the second. Take representatives in $[0,q)$. Obtain $\mathbf N_1$ as the lower right block of the
Hermite basis of
$\left[\begin{smallmatrix}\mathbf T_1&\I\\\mathbf S_1&0\end{smallmatrix}\right]$.
Elimination gives $\row(\mathbf N_1)=\row(\mathbf S_1\mathbf T_1^{-1})$.
This block input also contains all rows of $q\I$ in its span since
$q\mathbf T_1$ lies rowwise in $\row(\mathbf S_1)$. For $q=1$ take
$\mathbf T_1=\mathbf N_1=\I$ and zero coefficients.

\paragraph{Passing to the remaining columns.}
The same row combinations that produce $\mathbf T_1$ also give its
tails in the remaining columns. Put $\mathbf F_1=\cmod(\mathbf E_1\mathbf B_2,\mathbf S_2)$ and recurse on
\[
 \mathbf S_2,\qquad
 \mathbf B'=\cmod\left(
       \binom{\mathbf B_2+\mathbf C_1\mathbf F_1}{\mathbf N_1\mathbf F_1},
       \mathbf S_2\right).
\]
The first block clears the leading coordinates of $\mathbf B$ using
$\mathbf C_1$, and the second records combinations of $\mathbf T_1$
that vanish modulo $\row(\mathbf S_1)$.
If the recursive result is $\mathbf T_2,\mathbf N_2,\binom{\mathbf C_a}{\mathbf C_b}$
with the last matrix partitioned as $\mathbf B'$, return
\[
 \mathbf T=\begin{bmatrix}\mathbf T_1&\mathbf F_1\\0&\mathbf T_2\end{bmatrix},
 \quad
 \mathbf N=\begin{bmatrix}\mathbf N_1&\mathbf C_b\\0&\mathbf N_2\end{bmatrix},
 \quad
 \mathbf E=[\,\mathbf C_1\ \mathbf C_a\,].
\]
Omit empty blocks, ending the recursion when $r$ is the remaining width.

\paragraph{Verification.}
The top rows of $\mathbf T$ belong to the input span.
Their combinations with the input rows give $[\,0\ \mathbf B'\,]$ modulo
$\row(\mathbf S)$, so all rows of $\mathbf T$ belong to that span.
The two recursive congruences put $\mathbf B+\mathbf E\mathbf T$
and $\mathbf N\mathbf T$ in $\row(\mathbf S)$ rowwise. By triangularity
and induction $|\det\mathbf N\det\mathbf T|=\det\mathbf S$. Hence
$\row(\mathbf N\mathbf T)=\row(\mathbf S)$, giving the reverse containment
and all of \eqref{eq:slice}.

\paragraph{Bit complexity.}
The row count increases by the number of columns removed and never exceeds $n_0+m$, and $\sum rv=O(mu)$.
The short solves and Hermite computations cost
$\soft((n_0+m)r^{\omega-1+o(1)}v)$ per group. Each output column from the group
has $O(v)$ bits. In the two products involving $\mathbf F_1$ we have
$D_c(\mathbf C_1),D_c(\mathbf N_1)=O(rv)$, while
$D_r(\mathbf E_1)=O(rv)$. For $\mathbf E_1\mathbf B_2$ split the inner dimension
into batches of $m$ and use the exact product of Section~\ref{sec:products},
summing modulo $\mathbf S_2$. For $\mathbf B'$ batch the rows and use
the column-modular product. Over $O(\log(2m))$ groups the cost is
$\soft((n_0+m)m^{\omega-1+o(1)}u)$.

\begingroup
\small\raggedright
\phantomsection
\pdfbookmark[1]{References}{references}

\endgroup
\end{document}